\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Lower Bounds for the Erdos Discrepancy Problem},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Lower Bounds for the Erd\H{o}s Discrepancy Problem}
\author{Samuel Korsky}
\date{December 18, 2026}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cS}{\mathcal S}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cB}{\mathcal B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cC}{\mathcal C}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We prove that every sequence of $N$ signs has a homogeneous arithmetic progression on which the absolute sum is at least $c\log\log N$. For multiplicative signs we obtain the uniform lower bound $c(\log\log N)^2$. For each fixed multiplicative sign function, the discrepancy is at least $(\log N)^\kappa$ for infinitely many $N$, where $\kappa>0$ is absolute. For completely multiplicative signs the same conclusion holds for the absolute value of the $N$th partial sum.
\end{abstract}

\section{Introduction}\label{sec:introduction}

For a sequence of signs $x_1,\ldots,x_N$ put
\[
 D_x(N)=\max_{dm\le N}\left|\sum_{j=1}^m x_{dj}\right|,
 \qquad D(N)=\min_{x\in\{-1,1\}^N}D_x(N).
\]
Here $d$ and $m$ are positive integers. Thus $D(N)$ is the least discrepancy one can achieve on all homogeneous arithmetic progressions in $\{1,\ldots,N\}$. The restriction on the first term is important. For example, a long run of equal signs on a progression with difference $d$ need not contain even one multiple of $d$.

Erd\H{o}s asked in the 1930s whether every infinite sequence of signs has unbounded discrepancy~\cite[\S4.1]{mcn}. Equivalently, does $D(N)$ tend to infinity? Indeed, if arbitrarily long strings have discrepancy at most $A$, we can choose their first sign, then their second sign, and so on, at each step retaining arbitrarily long strings. The resulting infinite sequence has discrepancy at most $A$. On page~54 of his 1964 paper, Erd\H{o}s~\cite{erdos} suggested the stronger bound $D(N)\gg\log N$.

The logarithm would be best possible, even for completely multiplicative signs. Let $\chi_3$ be the nonprincipal character modulo $3$. Write $n=3^a m$ with $3\nmid m$, and put $f(n)=(-1)^a\chi_3(m)$. This is the variant with $f(3)=-1$ of the example discussed by Tao~\cite[Example~1.4]{tao}. The terms prime to $3$ cancel in pairs, and $f(3n)=-f(n)$. Hence, writing $S(k)=\sum_{n\le k} f(n)$, we have
\begin{equation}\label{eq:ternary}
 S(k)=\1_{k\equiv1\bmod3}-S(\lfloor k/3\rfloor).
\end{equation}
Thus $S(k)$ is the alternating sum of the indicators that the ternary digits of $k$ are one. Its absolute value is at most half the number of digits rounded up. Complete multiplicativity gives $\sum_{j\le k} f(dj)=f(d)S(k)$, so
\[
 D(N)\le\frac{\log N}{\log 9}+O(1).
\]
Even if we allow arbitrary signs $a_j$ at the powers of three, we cannot improve the leading constant within this family (see also~\cite[Example~1.6]{tao}). Indeed, put $g(3^j m)=a_j\chi_3(m)$ for $3\nmid m$, with $a_0=1$. Grouping terms by the exact power of three dividing them gives
\[
 \sum_{n\le k}g(n)=\sum_{j\ge0}a_j\1_{b_j=1},
 \qquad k=\sum_{j\ge0}b_j3^j,\quad b_j\in\{0,1,2\}.
\]
We can prescribe the first $s=\lfloor\log N/\log 3\rfloor$ digits and put all the others equal to zero. Put a one at each position carrying a most frequent sign among $a_0,\ldots,a_{s-1}$ and a zero elsewhere. The resulting sum has absolute value at least $s/2$.

This example illustrates one difficulty with the problem. The character itself has bounded sums on all homogeneous progressions, but it vanishes on the multiples of three. Filling in its zeros by repeating the sequence with the opposite sign on those multiples introduces a logarithm.

Tao~\cite{tao} proved in 2015 that the discrepancy is unbounded, even for sequences of unit vectors in a Hilbert space. His proof used a Fourier reduction from the Polymath5 project to random completely multiplicative functions, a logarithmically averaged form of the Elliott conjecture, and an analysis of functions that resemble Dirichlet characters. McNamara~\cite[Theorem~4.1.1]{mcn} gave a quantitative version, also for Hilbert space valued sequences. In his theorem the length is at most $M$ and the common difference is at most $\exp(M/(\log\log M)^{1/242})$. Taking $M=\lfloor(\log N)/2\rfloor$ gives
\[
 D(N)\gg_\eps(\log\log\log N)^{1/484-\eps}
\]
for every $\eps>0$. For a completely multiplicative sign function one can take $M=N$, since the common difference can be removed from the sum. This gives the bound $\gg_\eps(\log\log N)^{1/484-\eps}$ for the maximum of its partial sums. The distinction between the length of a progression and its last term accounts for a full logarithm in this comparison.

Our first theorem gives a lower bound in terms of the last term of the progression. We can also force a large change in a homogeneous prefix sum inside any prescribed interval.

\begin{theorem}\label{thm:general}
There are absolute constants $c,\eta>0$ such that for all sufficiently large $N$,
\[
 D(N)\ge c\log\log N .
\]
More precisely, put $S_d(m)=\sum_{j\le m}x_{dj}$ for an infinite sequence of signs. For every integer $Y\ge0$ there are positive integers $d,a,b$ with
\[
 Y<da<db\le Y+N,\qquad d\le\exp((\log N)^{2/5}),\qquad b-a\le(\log N)^\eta
\]
such that $|S_d(b)-S_d(a)|\ge c\log\log N$.
\end{theorem}

In particular one can prescribe an interval of length $N$ in which a homogeneous progression with a large sum must end. The order of the bound for the difference is sharp. Indeed, for the ternary example iterate~\eqref{eq:ternary} at both endpoints $\lceil\log(b-a)/\log 3\rceil$ times. Each step costs at most one, and the remaining indices differ by at most one. Thus all such differences are $O(\log\log N)$ under the length restriction in Theorem~\ref{thm:general}.

For a function $F\colon\mathbb N\to\{-1,1\}$ write $D_F(N)$ for the discrepancy of its first $N$ values. We call $F$ multiplicative if $F(mn)=F(m)F(n)$ whenever $(m,n)=1$, and completely multiplicative if this holds for all $m,n$.

\begin{theorem}\label{thm:mult}
There is an absolute $c>0$ such that every multiplicative sign function satisfies $D_F(N)\ge c(\log\log N)^2$ for all sufficiently large $N$. In particular, for every completely multiplicative sign function,
\[
 \max_{m\le N}\left|\sum_{n\le m} F(n)\right|\ge c(\log\log N)^2 .
\]
\end{theorem}

For ordinary multiplicative functions the restriction to coprime factors prevents us from pulling $F(d)$ out of every sum. This is why the first assertion concerns $D_F(N)$. The threshold in Theorem~\ref{thm:mult} is independent of $F$. When we fix $F$ and let $N$ vary, we obtain a stronger bound infinitely often.

\begin{theorem}\label{thm:fixed}
For some absolute $\kappa>0$, every multiplicative sign function $F$ satisfies
\[
 D_F(N)\ge(\log N)^\kappa\qquad\text{for infinitely many }N.
\]
In particular, if $F$ is completely multiplicative, then
\[
 \left|\sum_{n\le N}F(n)\right|\ge(\log N)^\kappa\qquad\text{for infinitely many }N.
\]
\end{theorem}

The integers $N$ may depend on $F$, but the exponent $\kappa$ is absolute. In particular,
\[
 \limsup_{N\to\infty}\frac{\log D_F(N)}{\log\log N}\ge\kappa
\]
for every multiplicative sign function $F$. Thus no such function can have discrepancy bounded by a fixed power of $\log\log N$ for all large $N$. Our argument leaves open whether a power of $\log N$ holds uniformly in $F$ at every sufficiently large $N$.

\emph{Outline of the proof.} The ternary example has a large Fourier coefficient at $1/3$, and restricting to multiples of $3$ repeats the same phenomenon. Sections~\ref{sec:average} and~\ref{sec:fourier} show that small discrepancy forces much of the Fourier mass onto small denominators after averaging over the common difference. The main input here is Pilatte's decoupling inequality.

For arbitrary signs we first show that almost all the mass on a typical interval comes from powers of a single prime. Here we use the fact that a sign has fourth moment one. The prime may depend on the interval. Restricting to multiples of $p^j$ moves a coefficient of denominator $p^v$ to a sum of coefficients of denominator $p^{j+v}$ in the original sequence. Different pairs $(j,v)$ can give the same exponent. The central step in Sections~\ref{sec:uniform}--\ref{sec:errors} is to collect these contributions without dividing by the number of representations. We choose a common numerator on each of several overlapping intervals of exponents, giving shorter intervals priority where they overlap.

For multiplicative signs the theorem of Klurman, Mangerel and Ter\"av\"ainen on short arithmetic progressions turns a large Fourier coefficient into a real character $\chi$ for which the primes of disagreement have small reciprocal sum. We call these primes exceptional. In a short interval we count the exceptional prime divisors of each integer and weight the count by $\chi$. A prime larger than the length can divide at most one term. This makes its contribution visible in a correlation even when the original sum is small. We show that the reciprocal sum of the exceptional primes must either grow very rapidly or be so small that we can use the Fourier coefficients of a modified character directly. Iteration gives Theorem~\ref{thm:mult}. Comparing the same interval of primes at two different lengths gives Theorem~\ref{thm:fixed}.

All logarithms are natural. Constants in $\ll$, $\gg$ and $O(\cdot)$ are absolute unless otherwise indicated. We use the classical Siegel--Walfisz theorem, Mertens' theorem and standard facts on Dirichlet characters as in~\cite{mv}.

\section{Averaging over the common difference}\label{sec:average}

Write $e(t)=\exp(2\pi it)$ and $\|t\|=\min_{n\in\mathbb Z}|t-n|$. We identify frequencies modulo one and integrate on $\T$. Let $\nu_r$ be the uniform measure on the reduced fractions of denominator $r$, with $\nu_1$ the point mass at zero. Write
\[
 L=\log N,\qquad V=\lfloor\exp(L^{1/10})\rfloor,\qquad R=\lfloor L^\eta\rfloor,
\]
where $\eta>0$ is a sufficiently small absolute constant. We shall use the fact that a certain average of correlations is nearly a linear combination of the Fourier coefficients of the $\nu_r$. The coefficients in this combination may initially have either sign.

\begin{lemma}\label{lem:average}
There is a random integer $P\le\exp(L^{1/3})$, all of whose prime factors exceed $\exp(L^{1/4})$, with the following property. Suppose $z$ is a string of signs on an interval $I$ of $M$ consecutive integers, where $N^{1/2}\le M\le 2N$, and extend $z$ by zero. There is a real signed measure $\mu$ of mass one which is a linear combination of the $\nu_r$ and Haar probability measure, with sum of absolute coefficients at most $R$. Uniformly for integers $|h|\le V^2$,
\begin{equation}\label{eq:average}
 \E_P\left[\frac P M\sum_n z(Pn)z(P(n+h))\right]=\int e(h\alpha)\,d\mu(\alpha)+O(R^{-100}).
\end{equation}
\end{lemma}

\begin{proof}
Choose a sufficiently small constant $\eps>0$ as in the decoupling inequality of Pilatte~\cite{pilatte}, in the form of Tao and Ter\"av\"ainen~\cite[Theorem~3.3]{tt}. Set
\[
 H=\exp(L^{3/10}),\quad H_0=\exp((\log H)^{1-\eps}),\quad
 J=\lfloor\gamma\log L\rfloor,\quad C=\exp\left(\frac{\eps\log\log H}{2J}\right),
\]
where $\gamma>0$ is sufficiently small in terms of $\eps$. For $1\le i\le J$ let $\cP_i$ consist of the primes satisfying $C^{2i-2}<\log p/\log H_0<C^{2i-1}$, and put $W_i=\sum_{p\in\cP_i}1/p$. By Mertens' theorem $W_i=\log C+o(1)$ uniformly in $i$. Take independent primes $p_i$ with probabilities $1/(p_i W_i)$ and put $P=\prod_i p_i$. The size assertions follow from $H_0<p_i<H$ and $P\le H^J$.

For $0<|h|\le V^2$ the left hand side of~\eqref{eq:average} equals
\[
 \frac{1}{M\prod_i W_i}\sum_{p_1,\ldots,p_J}\sum_{n\in I} z(n)z(n+hP)\prod_{i=1}^J\1_{p_i\mid n}.
\]
Replacing the last product by $\prod_i(\1_{p_i\mid n}-1/p_i)$ gives a quantity of size at most $O((2\log C)^{0.51J}/\prod_iW_i)$. Indeed, split $n$ into residue classes modulo $|h|$. On each class the shift becomes $\pm P$ and each divisibility condition becomes one residue condition, since $|h|<H_0$. The intervals have length at least $\exp((\log H)^{2.01})$, and $J\le\eps^2\log\log H$, as required in the cited theorem. With $\gamma$ fixed sufficiently small this bound is $O(L^{-c})$ for some $c>0$.

Expanding this one centered product expresses the required average, up to that error, as the alternating sum over nonempty $S\subseteq\{1,\ldots,J\}$ with signs $(-1)^{|S|+1}$ of
\[
 \E_P\left[\frac{B}{M}\sum_n z(Bn)z(B(n+hP/B))\right],\qquad B=\prod_{i\notin S}p_i.
\]
Fix one index $i\in S$ and condition on all the other primes. By Fourier inversion the expression to average over $p_i$ is the integral of $e(hp_i\alpha)$ against a positive measure independent of $p_i$, of mass $1+O(B/M)$. In fact, take the measure with density $(B/M)|\sum_n z(Bn)e(n\theta)|^2$ and map $\theta$ to $(P/(Bp_i))\theta$.

We give the details of the remaining prime average since the uniformity in $h$ will be useful. Divide $\cP_i$ into dyadic intervals $(U,2U]$, discarding at most two incomplete intervals of total reciprocal mass $O(L^{-1/4})$. Fix $\alpha$. On each interval for which there is a reduced fraction $a/r$ with
\[
 r\le V^2 L^{100},\qquad \|\alpha-a/r\|\le 1/(UV^3),
\]
use $\nu_r$ in place of the distribution of $p_i\alpha$. Otherwise use Haar measure. These choices are independent of $h$. There is at most one possible fraction even as $U$ varies, by the spacing of fractions and the lower bound on $H_0$.

In the first case replacing $\alpha$ by $a/r$ costs $O(1/V)$ in the normalized average. If $r/(r,h)\le L^{100}$, Siegel--Walfisz and partial summation give the asserted integral with error $O(L^{-2})$. Here reduction of units modulo a divisor is onto, with all fibers of the same size. For larger $r/(r,h)$ the integral is $O(1/\varphi(r/(r,h)))$, by the Ramanujan sum formula, and the prime average is $O(L^{-2})$ by Vaughan's estimate.

For clarity, the prime estimate used here and below is the classical bound for $\sum_{n\le u}\Lambda(n)e(n\theta)$ by a constant times $(u/\sqrt s+u^{4/5}+\sqrt{us})(\log(2u))^4$ when $|\theta-b/s|\le s^{-2}$ and $(b,s)=1$, as in~\cite{vaughan}. In the second case apply Dirichlet approximation to $h\alpha$ with denominator bound $\lfloor U/L^{100}\rfloor$. Unless the resulting denominator is at most $L^{100}$, the same estimate and partial summation suffice. In the exceptional case $\alpha$ is within $2L^{100}/U$ of a fraction of denominator at most $V^2 L^{100}$. Again this must be the same fraction for all such $U$. Writing $\rho$ for its distance from $\alpha$, the remaining intervals satisfy
\[
 V^{-3}<U\rho\le 2L^{100}.
\]
There are $O(\log V)$ of these, of total reciprocal mass $O(L^{-1/4}\log V)$. Thus the replacement has error $O(L^{-1/8})$ for each prime average. We may assign Haar measure also to the discarded endpoints.

Normalize the positive measures above to mass one, at a negligible cost. Averaging the replacements and taking the alternating sum gives mass one and total absolute weight at most $2^J$. Take $\eta=\gamma$. Since $\log(\log C)$ tends to infinity as $\gamma$ decreases, we may take $c>110\gamma$ above, while $2^J\le R$. This absorbs all errors in~\eqref{eq:average}. For $h=0$ the assertion follows by counting multiples of $P$.
\end{proof}

\section{Fourier coefficients of short intervals}\label{sec:fourier}

Suppose signs are given on $(Y,Y+N]$, where $Y$ is a nonnegative integer. Put $x(n)=0$ outside this interval. Let $A$ bound the absolute value of every sum over at most $R$ consecutive multiples of any $d\le\exp(L^{2/5})$ in the interval. Take $u$ uniform on $(Y,Y+N]$, independently of $P$, and set
\[
 B_d(\alpha;W)=\frac1W\sum_{u/d<n\le u/d+W}x(dn)e(-n\alpha),
 \qquad B_d(\alpha)=B_d(\alpha;V).
\]
The same point $u$ is used for all the common differences. Inserting $k\1_{k\mid n}=\sum_{i=0}^{k-1}e(-in/k)$ into the longer sum gives the exact identity
\begin{equation}\label{eq:restriction}
 B_{dk}(\alpha)=\sum_{i=0}^{k-1}B_d((\alpha+i)/k;kV).
\end{equation}

\begin{lemma}\label{lem:mass}
Let $d=bP$, where the positive integer $b\le\exp(L^{1/3})$ is fixed or random and independent of $u,P$. There are nonnegative numbers $w_r$ for $r\le R^6$ such that
\begin{equation}\label{eq:energy}
 \sum_{r\le R}r w_r\ll A^2,\qquad
 \sum_{2\le r\le K}w_r=1+O(A^2/K+R^{-2})\quad(2\le K\le R^{1/2}).
\end{equation}
For reduced $a/r$ with $r\le R^6$ and integers $V\le W\le RV$ we have
\begin{equation}\label{eq:stability}
 \E\left[|B_d(a/r)|^2\right]=\frac{w_r}{\varphi(r)}+O(R^{-90}),\qquad
 \E\left[|B_d(a/r;W)-B_d(a/r)|^2\right]\ll R^{-90}.
\end{equation}
For reduced fractions with $R^6<r\le V^{1/4}$ we have $\E\left[|B_d(a/r)|^2\right]\ll R^{-4}$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:average} to $z(n)=x(bn)$ on the interval of multiples after division by $b$, and average over $b$. Write $\mu=\sum c_r\nu_r+c_\infty\,d\alpha$ for the resulting measure. For clarity, if the starting point after division by $d$ is $v=u/d$, then $\lfloor v\rfloor$ is uniform apart from at most two incomplete cells. Any linear combination of the entries $x(d(\lfloor u/d\rfloor+j))$, $1\le j\le V^2/2$, with coefficients $\lambda_j$ has mean square
\begin{equation}\label{eq:form}
 \int\left|\sum_j\lambda_j e(j\theta)\right|^2d\mu(\theta)
 +O\left(R^{-100}\left(\sum_j|\lambda_j|\right)^2\right).
\end{equation}
Indeed, shifting the starting point in any pair of entries costs $O(d V^2/N)$ at the endpoints. The replacement of the number of multiples of $b$ by $N/b$ has smaller error.

The shift of the starting point contributes a common phase to the Fourier averages at a fixed frequency. Thus we can test~\eqref{eq:form} with $W^{-1}\sum_{j\le W}e(j(\theta-a/r))$. For denominators $r\le V^{1/4}$ the exact atom at $a/r$ contributes $c_r/\varphi(r)$. Every other fraction of denominator at most $V^{1/4}$ is at distance at least $V^{-1/2}$ and contributes $O(V^{-1})$ before multiplication by its weight. For $s>V^{1/4}$, use the fact that in an arc of length $\lambda$ the fraction of reduced residues modulo $s$ is $\lambda+O(2^{\omega(s)}/\varphi(s))$ by inclusion-exclusion, where $\omega(s)$ counts the distinct prime factors. On the arcs where $\|\theta-a/r\|$ is between $2^j/W$ and $2^{j+1}/W$ the squared average is $O(4^{-j})$. Summing these bounds and including the central arc gives $O(1/W+s^{-9/10})$ for the mean square over $\nu_s$. Haar measure contributes $1/W$. The same estimates apply to the difference of two such averages, whose value at the exact atom is zero. In particular $c_r/\varphi(r)\ge-O(R^{-100})$ for $r\le V^{1/4}$.

Take $w_r=\max(c_r,0)$ for $r\le R^6$. This proves~\eqref{eq:stability}, and $|c_r|\le R$ gives the asserted bound at larger denominators. Also
\[
 \sum_{r\le R^6}w_r\le 1+O(R^{-70}).
\]
Indeed, the normalized exponentials on $V$ consecutive integers at all these fractions have Gram matrix with diagonal one and off-diagonal entries $O(R^{12}/V)$. Apply Bessel's inequality with the resulting operator norm bound and take expectations.

Set $w_*=1-\sum_{r\le R^6}w_r$. For $s>R^6$ the mean square of $\sum_{j\le m}e(j\theta)$ over $\nu_s$ is $m+O(R^3/\varphi(s))$ for $m\le R$, since the Ramanujan sum at a nonzero integer $h$ is bounded by $(h,s)$. Thus~\eqref{eq:form} gives
\[
 w_*m+\sum_{r\le R^6}w_r\int\left|\sum_{j\le m}e(j\theta)\right|^2d\nu_r(\theta)\le A^2+O(R^{-1}).
\]
Average over $1\le m\le R$. At a point $\theta$ the averaged square is $\gg\min(R^2,\|\theta\|^{-2})$, by the sine formula for a geometric sum. The point $1/r$ alone gives $\gg r$ after division by $\varphi(r)$ for $r\le R$, and $\gg R^{1/2}$ for $R<r\le R^{3/2}$. For $r>R^{3/2}$ the arc $[0,1/R]$ has $\nu_r$-measure $\gg1/R$ by the same inclusion-exclusion estimate. Since $w_*\ge-O(R^{-70})$ and the atom at zero gives $\gg R^2$, these estimates imply~\eqref{eq:energy}.
\end{proof}

\section{Lifting the prime powers}\label{sec:arbitrary}

We prove the local assertion of Theorem~\ref{thm:general}. Through Section~\ref{sec:errors} put $T=\log R$. It suffices to prove that the maximum $A$ in Section~\ref{sec:fourier} satisfies $A\gg T$, since deleting the first summand of a block puts its left prefix endpoint in the prescribed interval. Suppose to the contrary that $A=o(T)$ along a sequence of strings with $N$ tending to infinity. Choose $d=bP$ as in Lemma~\ref{lem:mass}, taking
\[
 b=\prod_{p\le R}p^{e_p}
\]
with independent exponents uniform on $\{0,\ldots,\lfloor R^{20}\rfloor-1\}$. Then $\log b\ll R^{21}\le L^{1/3}$ and for each integer $k\le R$ the laws of $d$ and $dk$ differ in total variation by $O(R^{-19})$. This follows by translating the box of exponents. Put $K=\lfloor T^6\rfloor$.

If $a/r$ is reduced, $r\ge2$, and every prime factor of $k$ divides $r$, each fraction on the right of~\eqref{eq:restriction} at $\alpha=a/r$ is reduced with denominator $kr$. Cauchy's inequality,~\eqref{eq:stability} and the change of law give
\begin{equation}\label{eq:lifting}
 r w_r\le kr w_{kr}+O(R^{-14})\qquad(kr\le R).
\end{equation}
Indeed $\varphi(kr)=k\varphi(r)$, so the square of the sum costs just one factor $k$ after normalization.

\begin{lemma}\label{lem:powers}
We have $\sum_{p^v\le K,\,v\ge1}w_{p^v}=1-o(1)$.
\end{lemma}

\begin{proof}
For $r\le K$ divisible by two distinct primes, take its two smallest prime factors $p,\ell$. Apply~\eqref{eq:lifting} to $k=p^i\ell^j$ with $0\le i\le T/(4\log p)$ and $0\le j\le T/(4\log\ell)$. Averaging gives
\[
 w_r\ll\frac{\log p\log\ell}{rT^2}\sum_{i,j}rp^i\ell^j w_{rp^i\ell^j}+O(R^{-14}).
\]
For a given resulting integer $n$, the primes $p,\ell$ are its two smallest prime factors. The possible $r$ have the form $n' p^a\ell^b$, where $n'$ is the part of $n$ prime to $p\ell$ and $a,b\ge1$. Thus the sum of $\log p\log\ell/r$ over all such $r$ is at most $\log p\log\ell/((p-1)(\ell-1))\ll1$. Summing and using~\eqref{eq:energy} bounds the discarded mass by $O(A^2/T^2)+o(1)$. The claim follows.
\end{proof}

For $p\le K$ write $J_p=\lfloor\log K/\log p\rfloor$ and put
\[
 E_{p,v}(d)=\sum_{a\bmod p^v}^{*}|B_d(a/p^v)|^2,\qquad E_p(d)=\sum_{1\le v\le J_p}E_{p,v}(d).
\]
The star restricts a sum to reduced residues. We retain the dependence on the common starting point $u$ implicitly. The last lemma concerns the average of $\sum_p E_p(d)$. We now use the sign condition to show that at a typical sample a single summand accounts for almost all of it.

\begin{lemma}\label{lem:label}
With probability $1-o(1)$ there is a prime $p\le K$ with $E_p(d)\ge3/4$.
\end{lemma}

\begin{proof}
On the interval of $V$ indices in $B_d$ form the real trigonometric polynomial
\[
 Q(n)=\sum_{p\le K}Q_p(n),\qquad
 Q_p(n)=\sum_{v\le J_p}\sum_{a\bmod p^v}^{*}B_d(a/p^v)e(an/p^v).
\]
Write $\E_n\left[\cdot\right]$ for the uniform average over $n$ in this interval. By the Gram matrix estimate used earlier, $\sum E_p\le1+O(K^4/V)$. Also $\E_n\left[|x(dn)-Q(n)|^2\right]\le1-\sum E_p+O(K^4/V)$. Lemma~\ref{lem:powers} and~\eqref{eq:stability} imply $\sum E_p=1-o(1)$ and $\E_n\left[|x(dn)-Q(n)|^2\right]=o(1)$ outside a set of probability $o(1)$. We can also assume the interval lies inside the given string, the endpoint error being $o(1)$.

In moments of order at most six we may use independent uniform residues modulo $p^{J_p}$ for the different primes. Indeed each expanded term has period at most $K^6$, and there are at most $K^{12}$ terms with coefficients of modulus at most one. Each $Q_p$ has mean zero, second moment $E_p$, and modulus at most $2+O(K/V)$ by finite Fourier inversion on the residue classes modulo $p^{J_p}$, with the constant term removed. The sixth moment of $Q$ is bounded, since in its expansion every nonzero term uses each prime at least twice and $\sum E_p\le1+o(1)$. By Cauchy's inequality applied to $(Q-x)(Q^3+Q^2x+Qx^2+x^3)$, with $x=x(dn)$, we obtain $\E_n\left[Q^4\right]=1+o(1)$. Independence gives
\[
 \E_n\left[Q^4\right]\ge\left(\sum_p E_p\right)^2+4\sum_{p<\ell}E_p E_\ell-o(1).
\]
It follows that $\sum E_p^2=1-o(1)$ and hence $\max E_p=1-o(1)$.
\end{proof}

\section{Testing several prime powers at once}\label{sec:uniform}

Suppose the prime in Lemma~\ref{lem:label} is $p$ when the common difference is $dp^j$. By~\eqref{eq:restriction} the coefficients at $c/p^v$ in this new sequence come from coefficients at denominator $p^{j+v}$ in the original sequence. A difficulty is that the same exponent $l=j+v$ may arise from many different $j$. We shall group the $v$ in intervals $[D,2D)$ and test several exponents $l$ with a common numerator. The freedom to choose this numerator will give a factor $D\log p$, which pays for all the possible $j$ in such an interval.

Write $\xi=(d,u)$ and $\xi_k=(dk,u)$, and use $B_\xi$ for $B_d$ when we wish to indicate both variables. Throughout Sections~\ref{sec:uniform}--\ref{sec:errors} take $p\le K$ prime and use exponents $l$ in the range
\begin{equation}\label{eq:levels}
 R^{1/20}\le p^l\le R^{3/50}.
\end{equation}
Let $n_p=\lfloor 3T/(50\log p)\rfloor$. For a unit $b$ modulo $p^l$ put
\[
 U_{p,l}(b)=p^l |B_\xi(b/p^l)|,\qquad m_{p,l}=\E_b^*\left[U_{p,l}(b)\right].
\]
A starred average is uniform over the units of the indicated modulus. A function on units modulo $p^l$ can equally well be averaged modulo $p^{n_p}$ by reduction.

We first show how to permute the numerators by a further change of common difference. Choose $k$ independently of $\xi$, uniformly among the integers up to $R^{1/3}$ with no prime factor at most $z=T^{200}$. Put $b_p=k^{-1}\bmod p^{n_p}$.

\begin{lemma}\label{lem:rotate}
Each $b_p$, and each pair $b_p,b_{p'}$ for distinct primes, has the uniform distribution on the corresponding units up to relative error $O(T^{-80})$ at every point. For every $p,l$ as in~\eqref{eq:levels} and every fixed $c$ prime to $p$,
\begin{equation}\label{eq:unit}
 \E_{\xi,k}\left[p^l\left| B_{\xi_k}(c/p^l)-B_\xi(cb_p/p^l)\right|\right]\ll T^{-90}.
\end{equation}
\end{lemma}

\begin{proof}
For the distribution assertion count integers in a reduced class modulo $r$, where $r$ is $1$, $p^{n_p}$ or $p^{n_p}(p')^{n_{p'}}$. In each case $r\le R^{3/25}$. Sieve out the primes at most $z$ not dividing $r$ by the upper and lower inclusion-exclusion bounds at consecutive orders near $200\log T$. A squarefree product $a$ of the sieving primes gives $R^{1/3}/(ra)+O(1)$ multiples in the class. The total rounding error is at most $(1+z)^{202\log T}=\exp(O((\log T)^2))$. The tail of the density is at most
\[
 \sum_{i>199\log T}\frac1{i!}\left(\sum_{\ell\le z,\ \ell\ {\rm prime}}\frac1\ell\right)^i\ll T^{-100}.
\]
The product density is $\asymp1/\log z$ by Mertens' theorem. This proves the first assertion by the Chinese remainder theorem. We also obtain $\mathbb P(a\mid k)\ll(\log z)/a$ by counting all multiples of $a$.

Write $r=p^l$. In~\eqref{eq:restriction} there is one term of denominator $r$, with numerator $cb_p\bmod r$. The change of length in that term is covered by~\eqref{eq:stability}. For each $a\mid k$, $a>1$, there are $\varphi(a)$ terms of denominator $ra$, since $(k,r)=1$. For fixed $k$, after multiplication by $r$, their expected absolute sum is $\ll\sqrt{ra w_{ra}}+ra R^{-45}$ by~\eqref{eq:stability}. All these $a$ exceed $z$ and $ra\le R$. Averaging over $k$ and using~\eqref{eq:energy} gives a total error
\[
 \ll R^{-30}+(\log z)\sum_{z<a\le R^{1/3}}\frac{\sqrt{ra w_{ra}}}{a}
 \ll R^{-30}+A(\log z)z^{-1/2}\ll T^{-90}.
\]
\end{proof}

We next specify which frequencies we may test together. The cost of using a numerator will depend on the number of consecutive exponents for which we make the choice, even if we use only some of those exponents. This lets us bound the total number of possible tests before seeing the Fourier coefficients.

A \emph{block} $I$ will be an interval of $D_I$ consecutive exponents in~\eqref{eq:levels} for a single prime $p$, with $D_I\le J_p$. Give it weight $D_I\log p$ and one positive integer numerator $a_I\le p^{D_I/50}$ prime to $p$. Fix a sufficiently small absolute $\tau>0$ and a sufficiently large integer $h$. We allow a family of blocks of total weight at most $\tau T$. Blocks of the same length on the same prime must be disjoint. We can select any of the covered pairs $(p,l)$, provided that the selected exponents at each prime are at least $h$ apart. Assign each selected pair to the shortest block covering it, giving the frequency $a_I/p^l$. These rules define the lists of frequencies used below.

Given a list, write
\[
 \cL=\sum_{(p,l)\ {\rm selected}}\frac{U_{p,l}(b_pa_I)}{a_I}.
\]
For each signed sum of two or more distinct entries at a single prime $p$, let $l$ be its largest exponent and write the sum as $C/p^l$ with its actual signed integer numerator $C$. Define
\[
 \cR=\sum_{\text{such signed sums}}\frac{U_{p,l}(b_pC)}{|C|},
\]
counting both signs and every choice of entries. The numerator is a unit since only the term at $l$ survives modulo $p$.

\begin{lemma}\label{lem:test}
There is a nonnegative function $\mathcal E(\xi)$ with $\E_\xi\left[\mathcal E(\xi)\right]\ll T^{-30}$ such that, at each fixed $\xi$, every choice of list, even one depending on $k$, satisfies
\begin{equation}\label{eq:test}
 \E_k\left[\cL\right]\le C_1\big(A+\mathcal E(\xi)+\E_k\left[\cR\right]\big).
\end{equation}
The constant $C_1$ is absolute and independent of $h\ge2$.
\end{lemma}

\begin{proof}
Put $H=\lfloor R^{3/40}\rfloor$. On the $V$ consecutive indices defining $B_{\xi_k}$ average the sums of lengths one through $H$,
\[
 Z(n)=\frac1H\sum_{t=1}^H\sum_{j=1}^t x(dk(n+j)).
\]
We have $|Z|\le A$. With hats denoting normalized Fourier coefficients on this interval, shifting the endpoints gives
\[
 \widehat Z(\theta)=M(\theta)B_{\xi_k}(\theta)+O(H^2/V),\qquad
 M(\theta)=\frac1H\sum_{t=1}^H\sum_{j=1}^t e(j\theta).
\]
The geometric sum formula gives $|M(\theta)|\ll\min(H,\|\theta\|^{-1})$ and $|M(a_I/p^l)|\gg p^l/a_I$ since $H/p^l$ tends uniformly to infinity.

Let $\theta_i$ run through the list and form the nonnegative product
\[
 \mathcal P(n)=\prod_i\big(1+\Re(\lambda_i e(-n\theta_i))\big),\qquad |\lambda_i|=1,
\]
choosing the phases so that the linear terms in the average of $Z\mathcal P$ contribute $\sum_i|\widehat Z(\theta_i)|$. In every nonempty signed sum the reduced denominator is the product of the highest powers used at each prime, by reduction modulo each prime separately. Thus $\mathcal P$ has mean one over its period, which divides $\prod_{p\le K}p^{n_p}\le\exp(KT)\le V^{1/4}$. By positivity its mean on our interval is at most $1+V^{-3/4}$. Consequently the linear terms are bounded by $3A$ plus the sum of the absolute contributions of the higher terms. The absolute weights of all terms in the expansion sum to at most $2^{\tau T/\log 2}=R^\tau$, so the endpoint errors are negligible.

We bound all terms involving several primes uniformly before choosing the list. The number of possible signed sums over all lists is at most $R^{1/100}$ for sufficiently small $\tau$. To see this, fix a large real $B$. The number of possible block families is at most
\[
 e^{B\tau T}\prod_{p\le K}\prod_{D\ge1}(1+p^{-BD})^{O(T/\log p)}
 \le \exp\left(B\tau T+O\left(T\sum_{m\ge2}m^{-B}\right)\right).
\]
Indeed every family of admissible weight contributes at least $e^{-B\tau T}$ to the product, and there are $O(T/\log p)$ starting points at $p$. For each family the choices of numerators contribute at most $e^{\tau T/50}$, and there are at most $3^{\tau T/\log 2}$ choices of signs including zero. The shortest covering block is determined by the family. Choose $B$ large and then $\tau$ small.

The denominator $r$ of any term involving several primes is at least $R^{1/10}$. For each such fixed frequency $\theta$ we have
\[
 \E_{\xi,k}\left[|B_{\xi_k}(\theta)|\right]\ll R^{-1/10+o(1)}.
\]
For $r\le R$ this follows from $w_r\ll A^2/r$ and~\eqref{eq:stability}. For $R<r\le R^6$ use $w_r\ll1$, and for larger denominators use the last assertion of Lemma~\ref{lem:mass}. The change of law costs $O(R^{-19})$. Bounding the maximum by the sum, the expected contribution of all these terms is $\ll R^\tau H R^{1/100-1/10+o(1)}$, a negative power of $R$. The bound $|M|\ll H$ is what allows two different prime powers to give frequencies very close to one another.

It remains to make the replacement~\eqref{eq:unit} on the linear terms and the terms at one prime. All the signed sums at one prime have absolute value below $1/2$ by~\eqref{eq:levels}. For fixed largest exponent $l$ the signed numerators in a realized list are distinct. Indeed at the largest exponent where two choices differ, the difference after clearing that denominator is a unit times $\pm1$ or $\pm2$ modulo $p^h$, which cannot vanish. Thus the error for this $p,l$ is bounded by summing the absolute error in~\eqref{eq:unit} with weights $O(1/|c|)$ over all $0<|c|<p^l$ prime to $p$. These weights sum to $O(T)$ and there are $O(KT)$ pairs $p,l$. The total expectation is $O(KT^2T^{-90})$.

Take $\mathcal E(\xi)$ to be the conditional mean over $k$ of these uniform error bounds, including the mixed terms and endpoint errors. Using the lower multiplier bound on the linear terms and $|M(C/p^l)|\ll p^l/|C|$ on the others now gives~\eqref{eq:test}.
\end{proof}

Write $\Lambda=A+\mathcal E(\xi)$. The following consequence will let us discard small coefficients without losing a logarithm.

\begin{lemma}\label{lem:weights}
At fixed $\xi$, if $0\le w'_{p,l}\le B$ and $\sum_{p,l}w'_{p,l}\log p\le BT$, then
\begin{equation}\label{eq:weights2}
 \sum_{p,l}w'_{p,l}m_{p,l}\ll_B\Lambda .
\end{equation}
\end{lemma}

\begin{proof}
First take a set of pairs of weight $\sum\log p\le\tau T$. Split the exponents into classes modulo $h$ and in each class use singleton blocks with numerator one. Lemma~\ref{lem:rotate} gives $\E_k\left[\cL\right]\ge\tfrac12\sum m_{p,l}$ on this class. A signed sum with largest exponent $l$ and smallest exponent $l-jh$, $j\ge1$, has $|C|\ge p^{jh}/2$ by the geometric series. There are at most $4\cdot3^{j-1}$ such patterns at fixed $p,l,j$, and $\E_k\left[U_{p,l}(b_pC)\right]\le2m_{p,l}$. The coefficient of $\sum m_{p,l}$ in the error is therefore at most $16\sum_{j\ge1}3^{j-1}2^{-jh}$. Fix $h$ large enough to absorb this in~\eqref{eq:test}. Summing the classes gives $\sum m_{p,l}\ll_h\Lambda$ on the set. We may increase $h$ by an absolute amount later.

Order all pairs by decreasing $m_{p,l}/\log p$ and take the longest initial segment of weight at most $\tau T$. If any pairs remain, this segment has weight at least $\tau T/2$ since $\log K=o(T)$. Each remaining ratio is at most the weighted mean ratio on the segment, hence $O(\Lambda/T)$. Use the pointwise bound on $w'$ for the initial segment and the total weight bound for the rest.
\end{proof}

\section{Overlapping intervals of exponents}\label{sec:blocks}

We now choose a collection of candidate blocks at the original sample $\xi$. Only a small part of this collection will enter any one test. Put
\[
 \mathcal J=\{(p,j):p\le K,\quad .054T\le j\log p\le(.054+\tau/100)T\}.
\]
Call $(p,j)$ active if $E_p(dp^j)\ge3/4$, and let $X(\xi)$ be the sum of $\log p$ over active pairs. Then
\begin{equation}\label{eq:active}
 \E_\xi\left[X\right]\gg T,\qquad X\ll KT .
\end{equation}
Indeed for each $p$ there are $\asymp_\tau T/\log p$ indices $j$. Translation by $p^j$ changes the probability by $O(R^{-19})$, and the probabilities in Lemma~\ref{lem:label} sum to at least $1-o(1)$.

If $X\le T$ take all active pairs. Otherwise take an initial segment of the active pairs in any fixed order of total weight between $T/2$ and $T$. This is possible since $\log K=o(T)$. Denote the resulting set by $\mathcal J_0$. At a pair $(p,j)$ put
\[
 x_{j,v}(c)=|B_{\xi_{p^j}}(c/p^v)|,\qquad 1\le v\le J_p,\quad p\nmid c,
\]
suppressing $p$ from the notation. On $\mathcal J_0$ the sum of the squares over $v,c\bmod p^v$ is between $3/4$ and $2$. By~\eqref{eq:restriction},
\begin{equation}\label{eq:liftabs}
 x_{j,v}(c)\le \sum_{\substack{c'\bmod p^{j+v}\\c'\equiv c\bmod p^v}}
 |B_\xi(c'/p^{j+v})|+\Delta_{p,j,v}(c).
\end{equation}
Here $\Delta_{p,j,v}(c)$ is the sum over the same preimages of the absolute changes when the length $p^jV$ is replaced by $V$. Put $\Delta_{p,j,v}=\sum_c^*\Delta_{p,j,v}(c)$ and
\[
 \mathcal D(\xi)=T^{20}\sum_{(p,j)\in\mathcal J}\sum_{v\le J_p}\Delta_{p,j,v}.
\]
Since $p^{j+v}\le R^{3/50}$,~\eqref{eq:stability} gives $\E_\xi\left[\mathcal D(\xi)\right]\ll R^{-30}$. Summing~\eqref{eq:liftabs} over $c$ also gives $\sum_c^*x_{j,v}(c)\le m_{p,j+v}+\Delta_{p,j,v}$.

\begin{lemma}\label{lem:collection}
Fix a large absolute $L_0$. There is a collection $\cC$ of blocks $I=[j+D,j+2D)\cap\mathbb Z$ coming from $(p,j)\in\mathcal J_0$, where $D=D_I$ is dyadic, $D\le J_p$ and $L_D=D\log p\ge L_0$. For each block keep the coefficients $x_{j,v}(c)\ge L_D^{-4}$ with $D\le v<2D$ and $v\le J_p$, and write $e_I$ for their sum of squares. Then
\begin{equation}\label{eq:retained}
 \min(X,T)\ll \Lambda+\mathcal D+\sum_{I\in\cC} L_{D_I}e_I .
\end{equation}
On each prime, blocks of equal length $D$ have distance at least $10D$ and distinct lengths have ratio at least $F_0=2^{20}$, larger to smaller.
\end{lemma}

\begin{proof}
Group the $v$ in dyadic ranges $[D,2D)$. The resulting exponents $j+v$, even up to $j+2D-1$, satisfy~\eqref{eq:levels} since $2D\log p\le2\log K=o(T)$. Discard a whole range if $L_D<L_0$, and otherwise discard the coefficients below $L_D^{-4}$. With $\lambda_D=1$ in the first case and $\lambda_D=L_D^{-4}$ in the second, the discarded sum of squares with weight $\log p$ is bounded by
\[
 \sum_{(p,j)\in\mathcal J_0}\log p\sum_D\lambda_D
 \sum_{\substack{D\le v<2D\\v\le J_p}}\big(m_{p,j+v}+\Delta_{p,j,v}\big).
\]
The coefficient of $m_{p,l}$ is at most $\sum_D L_D\lambda_D\ll_{L_0}1$ since at most $D$ indices $j$ can give $l$ in one range. The sum of these coefficients weighted by $\log p$ is $O_{L_0}(T)$, by counting at most $D$ choices of $v$ per range for each $(p,j)$. Lemma~\ref{lem:weights} bounds the display by $O(\Lambda+\mathcal D)$.

For fixed $p,D$, divide the $j$-axis into cells of $D$ consecutive integers. In each cell with positive remaining mass choose a pair maximizing that mass. Its block has $L_D e_I$ at least the weighted mass in the cell. Keep the best of the sixteen classes of cell indices modulo $16$ for each $p,D$, and then the best of the twenty classes of $\log_2 D$ modulo $20$ for each $p$, always maximizing the sum of $L_D e_I$. This loses an absolute factor and gives the asserted separations.
\end{proof}

Let $E_I$ denote the reductions modulo $p^D$ of the residues $c$ of the kept coefficients in $I$. They are units and $|E_I|\le2L_D^8$. To decide which blocks can be used together we shall use one common unit $y$ modulo $p^{n_p}$ at each prime. A block of length $D$ can be used with numerator $a_I$ only when
\begin{equation}\label{eq:admit}
 p^{D/100}\le a_I\le p^{D/50},\qquad p\nmid a_I,\qquad a_I y\bmod p^D\in E_I .
\end{equation}
We must prevent cancellation among sums of frequencies at the same prime. The next two lemmas show that we can do so by deleting very few possible numerators. These deletions are made before choosing $y$.

\begin{lemma}\label{lem:patterns}
On one prime consider $g+1$ consecutive exponents and allow blocks of length at most $M$, with $M\log p\ge L_0$. Record the signed exponents used, separated by at least $h$, their assignments to the shortest covering blocks of a subcollection, and one residue $z_I\in E_I$ for each block used. For $\epsilon_0=10^{-5}$ there are at most $p^{\epsilon_0(g+M)}$ such records if $h$ and then $L_0$ are large enough. For a fixed record, specifying the numerator of one longest block used determines all the other numerators compatible with $a_Iy\equiv z_I\bmod p^{D_I}$ and~\eqref{eq:admit}.
\end{lemma}

\begin{proof}
Dividing the interval into pieces of $h$ exponents gives at most $(1+2h)^{1+(g+1)/h}$ signed choices. At most $2+g/D$ blocks of length $D$ meet the interval. Record for each whether it is absent or present and, if used, its residue. This determines the assignments. Apart from the signed choices the logarithm of the count is at most
\[
 \ll\sum_{\substack{D\le M\ {\rm dyadic}\\L_D\ge L_0}}(1+g/D)\log(2L_D)
 \ll (\log(2M\log p))^2+g\log p\,\frac{\log(2L_0)}{L_0}.
\]
These bounds give the required count, first choosing $h$ to handle the term proportional to $g/h$. Finally the longest numerator determines $y$ modulo the largest required power. Every other numerator is then determined modulo $p^{D_I}$ and is smaller than this modulus. The same observation applies to any subfamily.
\end{proof}

\begin{lemma}\label{lem:exclude}
From the range in~\eqref{eq:admit} for each $I$ one can exclude at most $p^{.007D_I}$ integers so that the following holds for all lists formed from the remaining choices. In a signed sum at one prime let $i,l$ be the least and greatest exponents used, $g=l-i$ and $M$ the maximum length of a block used. The numerator $C$ over $p^l$ satisfies
\begin{equation}\label{eq:separate}
 2|C|\ge
 \begin{cases}
 p^{g/2}&\text{if }g\ge M/2,\\
 p^{.005M}&\text{if }g<M/2.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Fix $I$ of length $D$. Consider intervals $[i,i+D]$ on which $I$ is used and no block of length greater than $D$ is used. By separation, $I$ is the only block of length $D$ used there. Write $x$ for an offset from $i$, $I(x)$ for the block assigned at a used offset, and $x_*$ for the first offset assigned to $I$. For each signed choice exclude all $a_I$ that can give
\begin{equation}\label{eq:exclusion}
 \left|\sum_{x\ {\rm used}}\epsilon_x a_{I(x)}p^{-x}\right|
 <p^{-x_*+.005D},\qquad \epsilon_x\in\{-1,1\},
\end{equation}
with any compatible choices for the smaller blocks. We need not require compatibility with $a_I$ itself when counting exclusions.

There are at most $2D+1$ interval starts and at most $p^{2\epsilon_0D}$ records per start. For each record the smaller numerators have at most $p^{D/(50F_0)}$ possibilities by Lemma~\ref{lem:patterns} applied to that subfamily. The coefficient of $a_I$ has modulus at least $p^{-x_*}/2$ by the spacing $h$. Thus the excluded integers for fixed data lie in an interval of length at most $4p^{.005D}$. Multiplying these bounds gives at most $p^{.007D}$ exclusions for sufficiently large $L_0$.

Now consider a signed sum with offsets measured from its first exponent $i$. Among blocks whose first used offset is at most a quarter of their length choose one of greatest length $D$. There is such a block at offset zero. No larger block is used in $[0,D]$, since its length would be at least $F_0D$ and it would qualify. Thus the prefix, padded with unused exponents if needed, avoids~\eqref{eq:exclusion}. For $x>D$ the length at a used offset is at most $4x$, by the choice of $D$. The tail has modulus $O(p^{-.92D})$, less than half the lower bound for the prefix since $x_*\le D/4$. Multiplying by $p^g$ gives
\[
 2|C|\ge p^{g-x_*+.005D}.
\]
If $g\ge M/2$ use $x_*\le M/4$. If $g<M/2$ and $D=M$ use $x_*\le g$. In the remaining case $g>M/4$ and $D\le M/F_0$, which gives the second bound as well.
\end{proof}

\section{Choosing the numerators}\label{sec:choices}

The gain from a block comes from using many different sizes of numerator. We begin with an elementary estimate which permits the set of choices to depend on the residue.

\begin{lemma}\label{lem:numerators}
Let $Q=p^D$ be sufficiently large. For each unit $z\bmod Q$ let $A_z$ be a set of integers prime to $p$ in $[Q^{1/100},Q^{1/50}]$ containing at least $H/8$ integers in each dyadic interval $[H,2H)$ contained in this range. If $G$ is nonnegative on the units modulo $Q$, then
\begin{equation}\label{eq:gain}
 \E_y^*\left[\max_{a\in A_{ay}}\frac{QG(ay)}a\right]
 \gg (\log Q)\left(\sum_{z\bmod Q}^* G(z)^2\right)^{1/2}.
\end{equation}
Subscripts and arguments are reduced modulo $Q$, and an empty maximum is zero.
\end{lemma}

\begin{proof}
Take a set of $m$ units. For $1\le d\le Q^{1/50}$ let $N_d$ count its ordered pairs whose ratio can be represented modulo $Q$ by a positive reduced fraction with both entries prime to $p$ and at most $d$. Call the larger entry the height. We claim that
\[
 N_d\ll m^{5/4}d^{1+1/16}.
\]
Join the pairs so counted, including loops. By symmetry and Cauchy's inequality there are at least $N_d^2/m$ ordered walks of length two. The product of the two ratios has height at most $d^2$, and the endpoints determine this fraction uniquely since $d^4<Q$. If its height is $\lambda$, the unreduced product has a common factor at most $d^2/\lambda$. For each possible factor the divisor bound gives $O(d^{1/8})$ ordered factorizations of the numerator and denominator together. Each determines the middle vertex. For fixed start the sum of $1/\lambda$ over endpoints is $O(\sqrt m)$, since at most $s^2$ fractions have height at most $s$. This proves the claim.

In one dyadic interval map the $\gg Hm$ pairs $(z,a)$ with $z$ in our set and $a\in A_z\cap[H,2H)$ to $y=z/a$. If two pairs have the same image, their ratio of residues has height $\lambda\le2H$ and allows at most $2H/\lambda$ pairs of numerators. Thus the sum of squares of the multiplicities of the images is
\[
 \ll H\sum_{\substack{d\le2H\\d\ {\rm dyadic}}}\frac{N_{\min(2d,2H)}}d
 \ll Hm^{4/3}.
\]
Use the claim up to $d=m$ and $N_d\le m^2$ thereafter. Cauchy's inequality gives $\gg Hm^{2/3}$ distinct images.

Take the $m$ largest entries of $G$ and let $G_m^*$ be the smallest of them. On every image the maximum in~\eqref{eq:gain} is at least $QG_m^*/(2H)$. For fixed $y$ these lower bounds over all contributing dyadic intervals sum to at most twice their maximum, by geometric decay. Averaging over $y$ and using $\gg\log Q$ intervals gives a lower bound $\gg(\log Q)m^{2/3}G_m^*$. Finally $\sum_m(G_m^*)^2\le(\sup_m m^{2/3}G_m^*)^2\sum_m m^{-4/3}$.
\end{proof}

Return to the collection $\cC$. At one prime $p$ and for a unit $y$ modulo $p^{n_p}$ call a block \emph{eligible} if it has a numerator satisfying~\eqref{eq:admit} outside the exclusions of Lemma~\ref{lem:exclude}. Call such a numerator allowed at $y$. Let $Q_p(y)$ denote the total weight of the eligible blocks at this prime. Under uniform choice of $y$,
\[
 \mathbb P(I\text{ eligible})\le |E_I|p^{D/50}/\varphi(p^D)\le4L_D^8p^{-.98D}.
\]
For each $p,D$ there are at most as many candidates as pairs of $\mathcal J_0$ on $p$. Consequently, on increasing $L_0$,
\begin{equation}\label{eq:eligible}
 \sum_{p\le K}\E_y^*\left[Q_p(y)\right]\le
 \sum_{(p,j)\in\mathcal J_0}\log p\sum_{D:\,L_D\ge L_0}4D L_D^8p^{-.98D}
 \le \tau T/1000 .
\end{equation}
The inner sum tends to zero uniformly in $p$ by exponential decay in $L_D$.

Retain an eligible block of length $D$ if all eligible blocks at that prime of length at most $D$ have total weight at most $\tau T/2$. In particular the retained weight is at most $\tau T/2$. Assign each covered exponent to its shortest retained block. Let $S_I(y)$ be the exponents assigned to $I$, with $S_I(y)=\varnothing$ if $I$ is not retained. Both retention of $I$ and $S_I(y)$ depend only on $y\bmod p^D$. This is the reason for giving shorter blocks priority. All candidates of any one length at this prime together have weight at most $\tau T/4$ for large $N$, since they are disjoint and their exponents in the coordinate $l\log p$ occupy an interval of length at most $\tau T/100+2\log K+\log p$.

For a block $I$ obtained from $(p,j)$ define, for $l=j+v\in I$ and $z\bmod p^D$ a unit,
\[
 G_l(z)=\sum_{\substack{c\bmod p^v\ {\rm kept}\\c\equiv z\bmod p^D}}x_{j,v}(c),
 \qquad G(z)=\sum_{l\in I}G_l(z),
\]
where $G_l=0$ for $v>J_p$. The support of $G$ is $E_I$, and $\sum_z^*G(z)^2\ge e_I$ by nonnegativity.

\begin{lemma}\label{lem:preserve}
For $z\in E_I$ and each dyadic interval $[H,2H)\subseteq[p^{D/100},p^{D/50}]$ there are at least $H/8$ allowed numerators $a$ in the interval such that, at $y=z/a\bmod p^D$, the block is retained and
\[
 \sum_{l\in S_I(y)}G_l(z)\ge G(z)/2.
\]
\end{lemma}

\begin{proof}
Choose $a$ uniformly among the integers prime to $p$ in the interval. There are at least $H/3$ choices. The excluded fraction is at most $3p^{-.003D}$. For a shorter candidate length $d$ at this prime we have $d\le D/F_0$. Since $H/p^d\ge p^{(1/100-1/F_0)D}$, counting integers in residue classes shows that $z/a\bmod p^d$ has probability at most $2/\varphi(p^d)$ at each unit, before exclusions.

By~\eqref{eq:eligible} the expected weight of eligible shorter blocks is at most $2\tau T/1000$. With probability at least $1-8/1000$ it is at most $\tau T/4$, which ensures retention of $I$ whenever $a$ is not excluded. At any $l\in I$ at most one block of each shorter length can cover $l$. The probability of coverage by any eligible shorter block is therefore at most
\[
 \sum_{d<D,\ L_d\ge L_0}8 L_d^8 p^{-.98d}\le 1/100 .
\]
Weighting by $G_l(z)$, the probability of losing more than half the mass is at most $2/100$. Removing the three exceptional events still leaves at least $H/8$ choices.
\end{proof}

We distinguish the unit $b$ at which Fourier coefficients are evaluated from the unit $y$ deciding the allowed choices. At one prime put
\begin{equation}\label{eq:opt}
 Y_p(b,y)=\max_{r\bmod h}
 \sum_{I\ {\rm retained}}\ \max_{a\ {\rm allowed\ at}\ y\ {\rm for}\ I}
 \sum_{\substack{l\in S_I(y)\\l\equiv r\bmod h}}\frac{U_{p,l}(ba)}a .
\end{equation}
This selects one class of exponents at the prime and one numerator for each retained block. Fix any rule for breaking ties. Charge the full weight of every retained block, even if it has no selected exponent.

\begin{lemma}\label{lem:lower}
At every fixed sample,
\[
 \sum_{I\in\cC}L_{D_I}e_I\ll h\sum_{p\le K}\E_b^*\left[Y_p(b,b)\right]+\mathcal D.
\]
\end{lemma}

\begin{proof}
Fix $I$ and first allow all classes of exponents. Let $Z_I(b)$ be the maximum of $\sum_{l\in S_I(b)}U_{p,l}(ba)/a$ over its allowed choices, with value zero if it is not retained. Conditional on $b\equiv y\bmod p^D$, the set being summed over and all possible choices of $a$ are fixed. For $z=ay\bmod p^D$ and $l=j+v\in I$, uniform lifting gives
\[
 \E_b^*\left[U_{p,l}(ba)\mid b\equiv y\bmod p^D\right]
 =p^D\sum_{\substack{c'\bmod p^l\\c'\equiv z\bmod p^D}} |B_\xi(c'/p^l)|
 \ge p^D\big(G_l(z)-\Delta_{p,j,v}\big)
\]
by~\eqref{eq:liftabs}, with zero error needed if $v>J_p$. Indeed the classes modulo $p^v$ belonging to different kept residues are disjoint.

For $z\in E_I$ let $A_z$ consist of the good choices from Lemma~\ref{lem:preserve} and elsewhere take all units in range. The maximum of the conditional means is a lower bound for the conditional mean of the maximum. Thus, with $\delta_I=\sum_{D\le v<2D,\,v\le J_p}\Delta_{p,j,v}$,
\[
 \E_b^*\left[Z_I(b)\mid b\equiv y\bmod p^D\right]\ge
 \frac12\max_{a\in A_{ay}}\frac{p^DG(ay)}a-p^D\delta_I .
\]
Values outside the support of $G$ contribute zero. Average over $y$ and apply Lemma~\ref{lem:numerators} to get $\E_b^*\left[Z_I(b)\right]\ge c L_D\sqrt{e_I}-p^D\delta_I$. Since $e_I\le2$, this suffices. Indeed $hY_p(b,b)\ge\sum_I Z_I(b)$ on this prime by summing over the $h$ classes in~\eqref{eq:opt}. Each error occurs at most once and $p^D\le K$. Summing proves the lemma.
\end{proof}

\section{Controlling the remaining signed sums}\label{sec:errors}

We have a lower bound for the test when $y=b$. For an upper bound it is helpful to allow $y=tb$ with $t$ any fixed unit. Put
\[
 M_p=\max_{t\in(\mathbb Z/p^{n_p}\mathbb Z)^\times} \E_b^*\left[Y_p(b,tb)\right]
\]
and choose a maximizing $t_p$. In particular $M_p\ge\E_b^*\left[Y_p(b,b)\right]$. We shall show that $\sum_p M_p\ll\Lambda$.

First fix $p$ and consider the signed sums in $\cR$ formed from the optimizing list in~\eqref{eq:opt}, with $b$ uniform and $y=tb$. There are two cases. If all the entries come from one block, the signed numerator has a common factor $a_I$. If two blocks occur, a congruence will determine the numerator of a long block from the other numerators.

\begin{lemma}\label{lem:within}
For every fixed $t$, the expected contribution of the sums using just one block at this prime is at most $\varepsilon_h M_p$, where $\varepsilon_h$ tends to zero as $h$ tends to infinity, uniformly in $p$.
\end{lemma}

\begin{proof}
In any such sum the numerator is $a_I c$, where
\[
 c=\sum_{v=0}^m\epsilon_v p^{vh},\qquad m\ge1,\quad
 \epsilon_0,\epsilon_m\in\{-1,1\},\quad \epsilon_v\in\{-1,0,1\}.
\]
We have $p\nmid c$ and $|c|\ge p^{mh}/2$. For this fixed pattern and a fixed last exponent there is at most one such sum. Its contribution is at most $2p^{-mh}U_{p,l}(cba_I)/a_I$. Summed over all last exponents and blocks this is at most $2p^{-mh}Y_p(cb,tb)$, since the original class and numerators are still feasible when the first argument is changed and the second is held fixed. Replacing $b$ by $b'=cb$ in the average gives
\[
 \E_b^*\left[Y_p(cb,tb)\right]=\E_{b'}^*\left[Y_p(b',(t/c)b')\right]\le M_p .
\]
There are $4\cdot3^{m-1}$ patterns for each $m$. Thus one can take $\varepsilon_h=8\sum_{m\ge1}3^{m-1}2^{-mh}$.
\end{proof}

\begin{lemma}\label{lem:between}
Uniformly in the fixed choices of $t$ at each prime, the expected contributions of signed sums involving at least two blocks on a single prime, summed over all primes with the uniform average taken separately at each prime, are $O(\Lambda)$.
\end{lemma}

\begin{proof}
Fix a prime $p$, last exponent $l$, span $g\ge h$ and maximum participating length $M$. For each record in Lemma~\ref{lem:patterns} on $[l-g,l]$, write
\[
 C=\sum_I C_I a_I,\qquad C_I=\sum_{r\ {\rm assigned\ to}\ I}\epsilon_r p^{l-r},
\]
using just the signed exponents. Fix the value of $w=bC\bmod p^l$. Since $C$ is a unit, each configuration of the numerators determines $b\bmod p^l$. All the required lengths are at most $l$, so the congruences in~\eqref{eq:admit} depend only on these digits of $b$.

If $g\ge M/2$ there are at most $p^{M/50}$ configurations by choosing one longest numerator. If $g<M/2$, there is a unique longest block $I_*$, by separation. Choose the remaining numerators first. There are at most $p^{M/(50F_0)}$ choices by Lemma~\ref{lem:patterns}. Put $C'=\sum_{I\ne I_*} C_Ia_I$. Since another block occurs, this sum has a unique term of least $p$-adic valuation when expanded over exponents. Thus $C'\ne0$ and $v_p(C')\le g$. The remaining numerator $a=a_{I_*}$ must satisfy
\[
 twa\equiv z_{I_*}(C_{I_*}a+C')\pmod {p^M}.
\]
Two solutions would give $C'(a-a')\equiv0\bmod p^M$ by cross multiplication. Hence $a\equiv a'\bmod p^{M-g}$, which forces equality since both are at most $p^{M/50}$.

These counts apply even if the list depends on higher digits of $b$. Each possible configuration at fixed $w$ can occur on a set of probability at most $1/\varphi(p^l)$. Sum over $w$ with weight $U_{p,l}(w)$ and use Lemmas~\ref{lem:patterns} and~\ref{lem:exclude}. The expected contribution at fixed $p,l,g,M$ is at most
\[
 2m_{p,l}p^{\epsilon_0(g+M)}
 \begin{cases}
 p^{M/50-g/2}&(g\ge M/2),\\
 p^{M/(50F_0)-.005M}&(g<M/2).
 \end{cases}
\]
In either case this is $\ll m_{p,l}p^{-.002(g+M)}$. There must be a block covering $l$ of length at most $M$. Summing geometrically in $g,M$ therefore gives a bound $O(m_{p,l}w'_{p,l})$, where
\[
 w'_{p,l}=\sum_{\substack{I\in\cC\ {\rm on}\ p\\l\in I}}p^{-.001D_I}.
\]
At most one block of each length covers $l$, so $w'_{p,l}\ll1$. Also
\[
 \sum_{p,l}w'_{p,l}\log p\le
 \sum_{(p,j)\in\mathcal J_0}\log p\sum_{D\ge1}Dp^{-.001D}\ll T
\]
by construction of $\cC$. Lemma~\ref{lem:weights} proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Use the common random integer $k$ of Lemma~\ref{lem:rotate}. At each prime form the list optimizing $Y_p(b_p,t_pb_p)$. Include the entire list for $p$ if the total retained weight at all other primes is at most $\tau T/2$. Each local weight is at most $\tau T/2$, so if even one list is included the full weight before omission is at most $\tau T$. Thus we have a permitted test for every $k$.

Conditional on $b_p$, the expected retained weight of the other primes is at most $2\tau T/1000$, by the pairwise distribution in Lemma~\ref{lem:rotate} and~\eqref{eq:eligible}. The local objective is fixed under this conditioning. The probability of including the prime is at least $9/10$ by Markov's inequality. For an upper bound on the errors we may drop the inclusion requirement by positivity. Using the marginal distributions and Lemmas~\ref{lem:within} and~\ref{lem:between}, we conclude that
\[
 \E_k\left[\cL\right]\ge\tfrac12\sum_p M_p,\qquad
 \E_k\left[\cR\right]\le C_2\Lambda+2\varepsilon_h\sum_p M_p.
\]
Thus~\eqref{eq:test} gives $\sum_p M_p\ll\Lambda$ on choosing $h$ so large that $2C_1\varepsilon_h<1/4$. The constants have been chosen in the order $\tau$, then $h$, then $L_0$. In particular the constant multiplying $\varepsilon_h$ is independent of the choice of $h$.

Combining Lemmas~\ref{lem:collection} and~\ref{lem:lower} gives, at every original sample,
\[
 \min(X,T)\ll A+\mathcal E(\xi)+\mathcal D(\xi).
\]
The sum of the two errors exceeds one with probability $O(T^{-30})$. Elsewhere the right hand side is uniformly $o(T)$, so $X=o(T)$ there. The exceptional samples contribute $O(KT^{-29})=o(T)$ to the mean by~\eqref{eq:active}. This contradicts $\E\left[X\right]\gg T$ and proves the asserted local lower bound for a block of consecutive multiples.

If the left prefix endpoint lies at or before $Y$, drop the first summand. This costs at most one and puts both endpoints in $(Y,Y+N]$. At least one of the two prefixes has absolute sum at least half the absolute difference. Taking $Y=0$ proves the bound for $D(N)$, after decreasing the absolute constant.
\end{proof}

\section{Finding a character}\label{sec:character}

We turn to multiplicative functions. The first step is to find a character from the Fourier mass in Lemma~\ref{lem:mass}. Only Sections~\ref{sec:average} and~\ref{sec:fourier} of the preceding argument will be needed. Put $t=\log L$ and allow a parameter $T$ in the range
\[
 t\le T\le L^{\beta},
\]
where $\beta>0$ is a sufficiently small absolute constant. In the argument below a factor $T^{O(1)}$ has an absolute exponent independent of $\beta$. We will use $T=\log\log N$ for Theorem~\ref{thm:mult} and $T=(\log N)^\beta$ for Theorem~\ref{thm:fixed}. We take $\beta<\eta/100$ so that $T^{10}\le R^{1/2}$. Whenever a fixed negative power of $L$ has to absorb one of these factors, we decrease $\beta$ accordingly. We assume throughout that $F$ is multiplicative, takes values in $\{-1,1\}$, and satisfies $D_F(N)\le T^2$.

\begin{lemma}\label{lem:character}
There is a primitive real Dirichlet character $\chi$ of conductor $q\le T^{10}$ such that
\begin{equation}\label{eq:pretend}
 \sum_{p\le N}\frac{1-F(p)\chi(p)}p\ll\log T .
\end{equation}
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:mass} with $Y=0$, $b=1$, $A=2T^2$ and $K=\lfloor T^{10}\rfloor$. For some $P$ and some $a/r$ with $2\le r\le K$, the mean square of $B_P(a/r)$ over the starting point is $\gg K^{-2}$. Write $X=N/P$. On changing variables to $u/P$ and omitting an initial interval of relative length at most $K^{-4}$, we can find a dyadic interval $[X_0,2X_0]\subseteq[0,X]$, $X_0\gg X/K^4$, on which this lower bound still holds. We may extend $F$ past $N$ in this calculation, at cost $O(V/X_0)$.

Split the sum into the $r$ residue classes and choose one whose contribution has mean square $\gg K^{-4}$. If $g$ is the greatest common divisor of that residue and $r$, write $n=gm$, $r=gs$. The function $F(Pgm)/F(Pg)$ is multiplicative in $m$, since its local values at each prime depend only on the corresponding valuation. Thus for a real multiplicative sign function $f_0$, a reduced class $b\bmod s$, $X_1=X_0/g$ and $h=V/g$ we have
\[
 \frac1{X_1}\int_{X_1}^{2X_1}\left|\frac1h
 \sum_{\substack{v<m\le v+h\\m\equiv b\bmod s}}f_0(m)\right|^2dv\gg K^{-4}.
\]
By Theorem~1.5 and Corollary~1.6 of Klurman, Mangerel and Ter\"av\"ainen~\cite{kmt}, the normalized sum can be replaced in mean square, with squared error $O(L^{-1/3000})$, by
\[
 \frac{\psi(b)}{\varphi(s)}\,\frac1{3X_1}\sum_{m\le 3X_1} f_0(m)\psi(m)
\]
for a real character $\psi\bmod s$, or by zero. Indeed take $Q=K$ and $\eps=L^{-1/3000}$ in their result. Then $\eps\ge(\log(h/Q))^{-1/200}$, $K<X_1^{\eps^{200}}$ and $(h/Q)^{\eps^2}>1000\log K$. Thus $s$ belongs to the set of admissible moduli, and the typicality condition is automatic since $s\le K$. The error bound for a single reduced class follows by keeping its nonnegative summand in the sum over classes and dividing by $h^2X_1$. The error is $o(K^{-4})$, so the mean value in the display is $\gg K^{-2}$ in absolute value.

For a real multiplicative function $G$ with $|G|\le1$, the mean value estimate of Hall and Tenenbaum~\cite{ht}, in the form~\cite[(1.1)]{gm}, gives
\[
 \frac1z\left|\sum_{n\le z}G(n)\right|\ll\exp\left(-c\sum_{p\le z}\frac{1-G(p)}p\right)
\]
for an absolute $c>0$. Apply this with $G=f_0\psi$. Passing to $F$ and the primitive character inducing $\psi$ changes the sum only at primes dividing $Pgs$, at cost $O(1+\log K)$. Also $\log X_1\asymp L$, so the remaining primes up to $N$ cost $O(1)$. This proves~\eqref{eq:pretend}.
\end{proof}

There is one local factor which can vanish. If $2\nmid q$, $F(2)\chi(2)=-1$ and $F(4)=-1$, put $f(n)=F(2n)/F(2)$. In every other case put $f=F$. Then $f$ is multiplicative, $f(p)=F(p)$ for odd primes, and
\begin{equation}\label{eq:twolocal}
 1+\sum_{j\ge1}\frac{f(2^j)\chi(2)^j}{2^{js}}\ge \frac14\qquad(s\ge1).
\end{equation}
Indeed, either the first sign is positive or the second is positive, unless $\chi(2)=0$. In the latter case the factor is one. The partial sums of $f$ up to $N/2$ are bounded by $D_F(N)$, since we use only the common differences one and two. Thus each interval sum in this range is bounded by $2D_F(N)$.

Define the multiplicative function $a$ by $f=a*\chi$, where $*$ denotes Dirichlet convolution. Thus $a(1)=1$ and
\[
 a(p^j)=f(p^j)-\chi(p)f(p^{j-1})\qquad(j\ge1).
\]
Call an odd prime $p\nmid q$ exceptional if $f(p)\ne\chi(p)$. For a real cutoff $Z\ge T^{20}$ write $a_Z$ for the restriction of $a$ to integers all of whose prime factors are at most $Z$, and put $g=a_Z*\chi$. Equivalently, $g(p^j)=f(p^j)$ if $p\le Z$ and $g(p^j)=\chi(p^j)$ if $p>Z$. In particular $|g|=1$, since $q\le Z$.

For a prime $p$ and $s\ge1$ put
\[
 H_p(s)=\sum_{j\ge0}\frac{a(p^j)\chi(p)^j}{p^{js}}.
\]
When $p\nmid q$ this is $(1-p^{-s})\sum_{j\ge0}f(p^j)\chi(p)^j p^{-js}$. For $p\mid q$ it is one. All these factors are positive and bounded away from zero by~\eqref{eq:twolocal} and the geometric series. Since $|a(p^j)|\le2$,~\eqref{eq:pretend} gives, uniformly for $Z\le N$,
\begin{equation}\label{eq:products}
 \prod_{p\le Z}H_p(s)\gg T^{-O(1)},\qquad
 \sum_d\frac{|a_Z(d)|+|a_Z(d)|^2}{d^{1-1/\log Z}}\ll T^{O(1)}.
\end{equation}
For the second estimate use $p^{1/\log Z}\le e$ for $p\le Z$ and sum the prime powers of exponent at least two separately. The first estimate also holds when any subset of the factors is omitted.

We write $\E_0\left[\cdot\right]$ for the average over a full period. For functions given by absolutely convergent sums of periodic means we use the same notation for the termwise mean. In particular
\begin{equation}\label{eq:principal}
 \E_0\left[g(n)\chi(n)\right]=\frac{\varphi(q)}q\prod_{p\le Z}H_p(1).
\end{equation}
This follows by writing $n=dm$ in each term of the convolution and averaging $\chi(m)^2$. The corresponding identity for a weighted average will rule out $q=1$.

\section{A test for exceptional primes}\label{sec:first}

For a set of primes $\cS$ write $\omega_{\cS}(n)=\sum_{p\in\cS}\1_{p\mid n}$ and $\rho(\cS)=\sum_{p\in\cS}1/p$. Throughout the rest of the proof let
\[
 Z=\exp(T^2),\qquad Y_0=\exp(L^{1/4}),\qquad Y_1=\exp(L^{1/2}),
 \qquad \delta(y)=\sum_{\substack{Z<p\le y\\p\ {\rm exceptional}}}\frac1p .
\]
We will compare two estimates for $\delta$. First we show that $\delta(Y_1)$ is small. In Section~\ref{sec:growth} we show that once $\delta(y)$ reaches $\exp(-10^{-6}T^2)$ it must grow by a factor of at least $L^{1/200}$ each time $y$ is replaced by $y^{200}$. There are about $(\log L)/(4\log 200)$ such steps between $Y_0$ and $Y_1$. When $T=\log L$ these bounds force $\delta(Y_0)$ below the threshold. In that case $f$ agrees with $g$ so often that we can estimate its partial sums from the Fourier coefficients of $g$. We carry this out in Section~\ref{sec:small}.

\begin{lemma}\label{lem:initial}
The character $\chi$ is nonprincipal and $\delta(Y_1)\le L^{-1/50}$.
\end{lemma}

\begin{proof}
Put $\sigma=L^{-9/10}$, $s=1+\sigma$ and use the average $\E_s\left[B(n)\right]=\zeta(s)^{-1}\sum_{n\ge1} B(n)n^{-s}$. We have
\[
 \zeta(s)^{-1}\sum_{n\ge1}f(n)\chi(n)n^{-s}
 =\prod_{p\mid q}(1-p^{-s})\prod_p H_p(s)\gg T^{-O(1)}.
\]
Indeed the factors beyond $N$ have total logarithm $O(\sum_{n>N}n^{-s})=o(1)$. If $q=1$, partial summation up to $N/2$ bounds the left hand side by $O(\sigma T^2+\exp(-L^{1/10}/2))$, a contradiction.

Let $\cS$ consist of the exceptional primes in $(Z,Y_1]$, and abbreviate $\rho=\rho(\cS)$. Choose a multiple $h$ of $q$ in $[L^{.08},2L^{.08}]$. Use the two sums
\[
 S(n)=\sum_{j=1}^h f(n+j),\qquad U(n)=\sum_{j=1}^h\chi(n+j)\omega_{\cS}(n+j).
\]
The point of $U$ is that for each $p\in\cS$ the $h$ events $p\mid n+j$ are disjoint, and $\sum_{j\le h}\chi(n+j)=0$. For a uniform residue modulo $p$ the contribution has mean zero and second moment at most $h/p$, conditional on $n\bmod q$.

We evaluate the correlation using $U_J=\max(-J,\min(U,J))$, where $J=L^{.17}$. In the term with $f(n+j)$ shift the averaging variable to $z=n+j$ and use the original weights at $z$. Their total variation under this shift is $O(\sigma j)$ by monotonicity, so the total cost is $O(\sigma h^2 J)$. Here and below divisibility indicators in translated tests are defined for all integers, including zero. Expand $f(z)$ as $\sum_{d\mid z}a(d)\chi(z/d)$. The new variable $m=z/d$ has the same averaging weights, with the extra factor $d^{-s}$. We have
\begin{equation}\label{eq:weights}
 \sum_d\frac{|a(d)|(1+\omega_{\cS}(d))^2}{d^s}\ll T^{O(1)}
\end{equation}
by the Euler product as in~\eqref{eq:products}, expanding the square and marking at most two prime factors.

For fixed $d,j$ first consider the periodic mean over $m$. In $U(dm-j)$ the primes dividing $d$ contribute exactly $\chi(dm)\omega_{\cS}(d)$. The other prime contributions are independent and centered conditional on $m\bmod q$, by the Chinese remainder theorem. Consequently the second moment is at most $h\rho+\omega_{\cS}(d)^2$ and
\begin{equation}\label{eq:diagonal}
 \E_0\left[\chi(m)U(dm-j)\right]=\frac{\varphi(q)}q\,\chi(d)\omega_{\cS}(d).
\end{equation}
To pass from the clipped weighted mean to this periodic mean, first omit $m\le Y_1^{10}$ at cost $O(J\sigma\log Y_1)$. On the remaining range remove the clipping using $|U-U_J|\le U^2/J$. The linear and quadratic expressions can be averaged term by term, since each term has period at most $qY_1^2$ and there are at most $O(h^2Y_1^2)$ terms. Partial summation on $m>Y_1^{10}$ gives error $O(Y_1^{-4})$ after summation, comparing with the periodic means times the weight of that range. Restoring the missing weight in~\eqref{eq:diagonal} costs $O(\sigma\log Y_1\,\omega_{\cS}(d))$.

Combining these bounds with~\eqref{eq:weights} gives
\[
 \frac1h\E_s\left[S U_J\right]
 =\frac{\varphi(q)}q\prod_p H_p(s)
 \sum_{p\in\cS}\frac{H_p(s)-1}{H_p(s)}
 +O\left(T^{O(1)}\left(\sigma hJ+J\sigma\log Y_1+\frac hJ\right)\right).
\]
Here $H_p(s)-1=-2p^{-s}+O(p^{-2s})$ for $p\in\cS$, and $p^{-s}\asymp1/p$. All main terms have the same sign. This prevents cancellation between different exceptional primes. On the other hand $|S|\le 2T^2$ up to $N/2-h$, with negligible tail. The same period calculation with $d=1$ bounds $\E_s\left[|U_J|\right]$ by $\sqrt{h\rho}+O(J\sigma\log Y_1+Y_1^{-2})$. It follows that
\[
 \rho\ll T^{O(1)}(L^{-.04}+L^{-.09}),
\]
where we used $\rho\ll\log T$. This proves the lemma.
\end{proof}

\section{A second moment for the truncated function}\label{sec:variance}

We need to remove a truncation from a test like the one in Section~\ref{sec:first}, now with a much longer sum. The bound $|g|\le1$ would lose a factor of the length. We first control the small divisors in $g=a_Z*\chi$ by Bessel's inequality. We then show that a large second moment would have to come from prime powers that appear for the first time beyond our cutoff. Testing against these prime powers bounds their contribution. Throughout this section $\E_X\left[\cdot\right]$ means the average over integers $1\le n\le X$, where $Y_0/2\le X\le Y_1$. Write $D=D_F(N)$ and $G_h(n)=\sum_{j\le h}g(n+j)$.

We give some details on the passage to periodic means. Set $D_*=\exp(T^8)$. By~\eqref{eq:products},
\begin{equation}\label{eq:tail}
 \sum_{d>D_*}|a_Z(d)|/d\le T^{O(1)}\exp(-T^6).
\end{equation}
For $0\le j\le Z$ the mean absolute error in cutting the convolution for $g(n+j)$ at $D_*$ is at most twice this, by counting multiples. For the retained terms we have $\sum_{d\le D_*}|a_Z(d)|\le D_* T^{O(1)}$. For second moments one can truncate directly in mean square. Indeed,
\[
 \sum_{d,e}\frac{|a_Z(d)a_Z(e)|}{[d,e]}(de)^{1/(2\log Z)}\ll T^{O(1)},
\]
where $[d,e]$ is the least common multiple. To see this, the terms with maximum local exponent one cost $O(1/p)$ only at primes dividing $q$ or with $a(p)\ne0$, and those with larger maximum exponent have summable cost. Thus the mean square of the omitted terms is $\ll T^{O(1)}\exp(-T^6/2)$, by counting multiples of $[d,e]$. These estimates hold also for periodic means. For the retained terms, averaging a bounded periodic function of period $b$ costs at most $2b/X$ times its supremum. In particular for $h\le Z$ we have
\begin{equation}\label{eq:period}
 \E_X\left[|G_h|^2\right]=\E_0\left[|G_h|^2\right]+O(\exp(-T^5)).
\end{equation}
The same argument works for products with a fixed number, at most four, of sums of divisibility indicators for prime powers at most $Z^3$, and for individual Fourier coefficients of denominator at most $qZ$. All periods and sums of absolute coefficients after truncation are $\le D_*^{O(1)}$.

\begin{lemma}\label{lem:bessel}
Suppose $\E_X\left[|f(n)-g(n)|\right]\le\Delta$. There is an absolute constant $B>0$ such that whenever $1\le M\le Z$ and $M\Delta\le T^{-B}$,
\[
 \sum_{d\le M}|a_Z(d)|^2\ll T^{O(1)} .
\]
\end{lemma}

\begin{proof}
For $d\le Z$ put $b_d=\E_0\left[g(n)e(-n/(qd))\right]$. The Gauss sum formula for a primitive character gives
\begin{equation}\label{eq:gauss}
 b_d=\frac{\tau(\chi)\chi(-1)}{qd}\sum_{m\ge1}\frac{a_Z(dm)\chi(m)}m,\qquad |\tau(\chi)|=\sqrt q .
\end{equation}
In fact a divisor $k$ from the convolution contributes only when the fraction $k/(qd)$ has reduced denominator $q$. This is equivalent to $k=dm$ with $(m,q)=1$. Averaging over the remaining variable then gives~\eqref{eq:gauss}.

If $d$ is odd and $a_Z(d)\ne0$, each local factor at $p^j\Vert d$, $p\nmid q$, has absolute value at least $2-2/(p-1)$, by separating its first term. At $p\mid q$ the factor has absolute value one. Hence
\begin{equation}\label{eq:individual}
 qd\,|b_d|\gg T^{-O(1)}|a_Z(d)|.
\end{equation}
Here the product of $1-1/(p-1)$ over odd $p\mid d$ is $\gg 1/\log(2d)$ by Mertens' theorem and $\log(2d)\ll T^2$.

Let $S_f(n)=\sum_{m\le n}f(m)$. Summation by parts and the periodic approximation give
\[
 \left|(1-e(-1/(qd)))\E_X\left[S_f(n)e(-n/(qd))\right]-b_d\right|
 \le\Delta+O(D/X+\exp(-T^5)).
\]
For $d\le M$ the error after multiplication by $qd$ can be made smaller than half the lower bound in~\eqref{eq:individual}. The frequencies $1/(qd)$ are separated by at least $1/(qM^2)$. Bessel's inequality, with the off-diagonal entries of the Gram matrix bounded by $O(qM^2/X)$, now proves the claim for odd $d$ since $|S_f|\le D$. Restoring the powers of two costs $O(1+\log M)$.
\end{proof}

\begin{lemma}\label{lem:variance}
Suppose $1\le M\le Z$ and $\sum_{d\le M}|a_Z(d)|^2\ll T^{O(1)}$. For each prime $2q<p\le Z$ let $v_p$ be the least power of $p$ exceeding $M$ for which $a(v_p)\ne0$, if such a power exists. Write $\rho=\sum_p1/v_p$ over these choices. Then, for $h\le Z$,
\[
 \E_X\left[|G_h|^2\right]\ll T^{O(1)}(1+h/M+h\rho).
\]
\end{lemma}

\begin{proof}
Put $C_d(n)=\sum_{j\le h,\,d\mid n+j}\chi((n+j)/d)$. For $r=(d,e)$, the two residues modulo $qd$ and $qe$ are independent conditional on the residue modulo $qr$. For a given $j$ the congruence $d\mid n+j$ first requires $r\mid n+j$. If $(d/r,q)=1$, the remaining congruence has conditional probability $r/d$ and determines $(n+j)/d$ modulo $q$. The conditional mean of $C_d$ is therefore
\[
 \frac r d\sum_{\substack{j\le h\\r\mid n+j}}\chi\big((n+j)/r\big)\overline{\chi(d/r)}
\]
if $(d/r,q)=1$, and is zero otherwise. For the latter assertion, averaging a primitive character in a fixed class modulo a proper divisor of $q$ gives zero. The character sum has modulus at most $q$, and for $h<r$ it vanishes outside a proportion $h/r$ of the classes. Therefore
\[
 \left|\E_0\left[C_d C_e\right]\right|\le q^2\frac{r^2}{de}\min(1,h/r).
\]
Expand the square using~\eqref{eq:period}, group by $r$, and drop the coprimality condition on $d/r,e/r$. The bound to estimate, apart from $q^2$, is
\[
 \sum_r\min(1,h/r)\left(\sum_b\frac{|a_Z(rb)|}{b}\right)^2.
\]

For each $p^j\Vert r$ increase $j$ to the least $k\ge j$ for which $a_Z(p^k)\ne0$. If this is impossible the inner sum vanishes. Otherwise let $d$ be the resulting multiple of $r$. Factoring the inner sum bounds it by
\[
 T^{O(1)}\,|a_Z(d)|\,r/d .
\]
Indeed, for $p\mid r$ the nonzero local coefficients have constant modulus, either one or two. After the first nonzero term the local absolute series costs at most a further factor $(1-1/p)^{-1}$. Their product is $O(\log Z)$, and the primes outside $r$ contribute at most the absolute product in~\eqref{eq:products}. Summing over $r\mid d$ costs another factor $O(\log Z)$ since $(r/d)^2\min(1,h/r)\le(r/d)\min(1,h/d)$. It remains to bound
\begin{equation}\label{eq:crossing}
 \sum_d |a_Z(d)|^2\min(1,h/d).
\end{equation}

The terms $d\le M$ are covered by hypothesis. For $d>M$, order its exact prime power factors by increasing prime and stop at the first product $uv>M$, where $u\le M$ is the preceding product and $v$ is the last prime power added. The remaining factors cost at most $\sum_b|a_Z(b)|^2/b\ll T^{O(1)}$. If $v\le M$, use $1/(uv)\le1/M$ and the hypothesis twice, giving $O(T^{O(1)}h/M)$. If $v>M$, sum the geometric series over powers of each prime. The primes at most $2q$ cost $O(q/M)$, and the others cost $O(\rho)$. This gives the required estimate for~\eqref{eq:crossing}.
\end{proof}

\begin{lemma}\label{lem:short}
Let $L^{.018}\le h\le Z^{1/10}$ and suppose
\[
 \E_X\left[|f(n)-g(n)|\right]\le\Delta,\qquad h\Delta\le L^{.006}.
\]
Then
\[
 \E_X\left[|G_h|^2\right]\ll T^{O(1)}(1+h\Delta).
\]
\end{lemma}

\begin{proof}
With $B$ from Lemma~\ref{lem:bessel}, take $M=\lfloor h/(T^{B+2}(1+h\Delta))\rfloor$. Then $M\gg L^{.01}$ by our choice of $\beta$. Lemmas~\ref{lem:bessel} and~\ref{lem:variance} apply. We show that the $\rho$ of Lemma~\ref{lem:variance} satisfies $M\rho\ll T^{O(1)}$.

If any lower power of $p$ has nonzero coefficient, that power is at most $M$. There are $T^{O(1)}$ such primes by Lemma~\ref{lem:bessel}, and their contribution to $M\rho$ is acceptable. Omit them and redefine $\rho$ accordingly. We may also discard $v_p>Z^3$, whose reciprocal sum is at most $Z^{-2}$. Let $k$ be a multiple of $q$ in $[M/2,M]$ and put
\[
 W(n)=\sum_{p}\epsilon_p\sum_{j\le k}\chi(n+j)\1_{v_p\mid n+j},
\]
where the signs $\epsilon_p$ will be chosen below. Conditional on $n\bmod q$, the terms indexed by $p$ are independent in the periodic mean. Each is centered, of modulus at most one, and supported on a proportion $k/v_p$. Expanding the fourth power gives
\[
 \E_X\left[W^4\right]\ll k\rho+(k\rho)^2+\exp(-T^5).
\]
To pass from the periodic mean to $\E_X\left[W^4\right]$, expand the fourth power. Each term involves at most four moduli, each at most $Z^3$.

We claim that the signs can be chosen so that
\begin{equation}\label{eq:W}
 \E_X\left[G_k W\right]\ge T^{-C_2} k\rho-O(\exp(-T^5))
\end{equation}
for some absolute $C_2$. In the term of $G_k$ at $z=n+i$ write $z=dm$. For $p\nmid d$ all the $k$ congruences $v_p\mid dm+j-i$ have the same density independently of $m\bmod q$, so their character weights sum to zero. If $p\mid d$ and $a_Z(d)\ne0$, then $v_p\mid d$ by the deletion just made. Only $j=i$ survives. The periodic contribution for this prime is therefore
\[
 k\epsilon_p\frac{\varphi(q)}q
 \prod_{\substack{\ell\le Z\\\ell\ne p}}H_\ell(1)
 \sum_{j:\,p^j\ge v_p}\frac{a_Z(p^j)\chi(p)^j}{p^j}.
\]
The last sum has modulus at least $1/v_p$ by its first term, since $p>2q$. Choosing its sign for $\epsilon_p$ proves~\eqref{eq:W}. The errors in the periodic approximation are covered by~\eqref{eq:tail}.

Finally $\E_X\left[|G_k|\right]\le 2D+k\Delta+O(k^2/X)\ll T^{O(1)}$, and Lemma~\ref{lem:variance} gives $\E_X\left[|G_k|^2\right]\ll T^{O(1)}(1+k\rho)$, including the discarded primes. H\"older's inequality gives
\[
 \left|\E_X\left[G_k W\right]\right|\le\left(\E_X\left[|G_k|\right]\right)^{1/2}\left(\E_X\left[|G_k|^2\right]\right)^{1/4}\left(\E_X\left[W^4\right]\right)^{1/4}
 \ll T^{O(1)}(1+k\rho)^{3/4}.
\]
Comparison with~\eqref{eq:W} gives $M\rho\ll T^{O(1)}$. Applying Lemma~\ref{lem:variance} at $h$ gives the assertion since $h/M\ll T^{B+2}(1+h\Delta)$.
\end{proof}

\section{Growth of the exceptional set}\label{sec:growth}

The test in Section~\ref{sec:first} detects the primes up to $y$. We must also estimate the effect of the primes between $y$ and the end of the averaging interval. The following counting lemma supplies the required independence for one or two congruences. It allows an arbitrary subset of the larger primes.

\begin{lemma}\label{lem:count}
Let $Y_0\le y\le Y_1$, $y^{100}\le X\le y^{201}$ and $w=L^{1/10}$. Let $\cS\subseteq(Z,y]$ and $\cD\subseteq(y,3Xe^{-w}]$ be sets of primes with reciprocal sums at most one. Take $d\le D_*$ coprime to all these primes, and one or two nonzero shifts $t_i$ of absolute value below $Z$. For two shifts assume also $|t_1-t_2|<Z$. Put $W(n)=\prod_i\omega_{\cS}(n+t_i)$. If $|\Psi(\ell,m)|\le1$ and $\Psi$ is periodic modulo $q$ in $m$, then
\begin{equation}\label{eq:count}
 \frac1X\sum_{\ell\in\cD}\sum_{m\le X/(d\ell)}
 \Psi(\ell,m)\big(W(d\ell m)-\E_0\left[W\right]\big)
 \ll Z^{-1/4}/d .
\end{equation}
\end{lemma}

\begin{proof}
Expand the product over primes. After incompatible conditions have been dropped, we obtain a list of classes $a\bmod b$ with $b\le y^2$, $(a,b)=1$ and prime divisors in $\cS$. Absorb $d^{-1}$ into $a$. The periodic mean is $\sum 1/b$. With repetitions retained we have
\[
 \sum_{b,a}1/b\ll1,\qquad
 \sum_{b,a}\sum_{b',a'}1/[b,b']\ll1 .
\]
Indeed group the at most four slots according to equality of their primes. Each distinct prime then contributes a reciprocal.

Write $X'=X/d$. For $\ell\le X'/y^8$, average in $m$ over periods $bq$. The error for each class is $O(q)$ by splitting into the $q$ classes modulo $q$ and counting one progression on each. The total error before division by $X$ is $O(qX'/y^6)$.

Divide the larger $\ell$ into dyadic intervals $(E,2E]$ and set $M=X'/E$, so that $e^{w/2}\le M\le 2y^8$ and $E\ge y^{90}$. Split $m$ by its residue modulo $q$. For each residue, Cauchy's inequality allows us to bound the sum of absolute errors over $\ell\in\cD$ by the square root of $2E$ times the square root of
\[
 \sum_{E<l\le2E}
 \left|\sum_{\substack{m\le X'/l\\ m\equiv c\bmod q}}
 \sum_{b,a}\left(\1_{lm\equiv a\bmod b}-1/b\right)\right|^2.
\]
In this last sum $l$ runs over all integers. Terms with $(m,b)>1$ have zero indicator, and the total of their subtracted means for each $l$ is $O(M/Z)$, since at most two primes divide $b$.

For the remaining terms expand the square and fix $m,m'$. The upper bounds on $m,m'$ merely shorten the interval for $l$. The product of the two centered indicators has average zero over a period if $(b,b')=1$. Otherwise, writing $r=(b,b')>1$, the absolute value of its mean is at most
\[
 \frac{\1_{m'\equiv a'a^{-1}m\bmod r}}{[b,b']}+\frac1{bb'}.
\]
There are at most $M(M/r+1)$ admissible pairs in the first term, and $r>Z$. Completing the period costs $O(1)$ for each pair of classes and integers, by counting the simultaneous progression and the two individual ones. Thus the square sum is
\[
 \ll EM^2(1/Z+1/M)+M^2 y^4 .
\]
Taking square roots and summing over the $q$ classes and $O(\log X)$ intervals proves~\eqref{eq:count}, since $T\ge\log L$ and $T^8=o(w)$.
\end{proof}

\begin{lemma}\label{lem:growth}
Put $\lambda=10^{-6}$. If $Y_0\le y$, $y^{200}\le Y_1$ and $\delta(y)\ge\exp(-\lambda T^2)$, then
\[
 \delta(y^{200})>L^{1/200}\delta(y).
\]
\end{lemma}

\begin{proof}
Suppose otherwise and write $\delta=\delta(y)$ and $\delta'=\delta(y^{200})$. By Lemma~\ref{lem:initial},
\[
 \delta\le\delta'\le\min(L^{.005}\delta,L^{-.02}).
\]
Take a large absolute $C_0$ and let $h$ be the least multiple of $q$ at least $T^{C_0}/\delta$. Then $L^{.02}\le h\le Z^{2\lambda}$. Throughout this proof constants in polynomial factors in $T$ may depend on $C_0$.

We want a little space between the largest primes used in Lemma~\ref{lem:count} and the averaging endpoint. Partition $[100\log y,200\log y]$ into disjoint intervals of length $w=L^{1/10}$, ignoring a final remainder. Some interval $[v,v+w]$ has exceptional reciprocal sum $O(L^{-.15}\delta')$ on the corresponding prime range. Put $X=\lfloor e^{v+w}/2\rfloor$, let $\cS$ be the exceptional primes in $(Z,y]$ and $\cD$ those in $(y,e^v]$. Define
\[
 U(n)=\sum_{j\le h}\chi(n+j)\omega_{\cS}(n+j),\qquad
 V_{\cB}(n)=\sum_{j\le h}\omega_{\cB}(n+j).
\]
We retain the notation $S,G_h$ for the sums of $f,g$, and write $G_{\cB}(n)=\sum_{j\le h}g(n+j)\omega_{\cB}(n+j)$.

Except for integers having a repeated prime factor above $Z$, the quotient $f/g$ changes sign once for each exceptional prime above $Z$ dividing the integer. Keeping only the terms of degree at most one gives
\begin{equation}\label{eq:linear}
 \E_X\left[|S-G_h+2G_{\cS}+2G_{\cD}|\right]
 \ll h\left(Z^{-1}+(\delta')^2+L^{-.15}\delta'\right).
\end{equation}
Indeed, an integer with $k$ distinct marked prime factors has linearization error $O(k(k-1))$ when $k\ge2$. A repeated factor or an omitted prime costs an additional $O(1)$ in the sign. Count the relevant squares, pairs and single primes up to $X+h\le 2X\le e^{v+w}$. The same count gives $\E_X\left[|f-g|\right]\ll\delta'+1/Z$. Since $h(\delta'+1/Z)\ll T^{C_0}L^{.005}=o(L^{.006})$ for sufficiently small $\beta$, Lemma~\ref{lem:short} applies.

Multiply the difference inside the absolute value in~\eqref{eq:linear} by $U_J=\max(-J,\min(U,J))$, where $J=L^{.011}$. We detail the removal of the clipping on the $g$ terms. First,
\begin{equation}\label{eq:moments}
 \E_X\left[U^2\right]\ll h\delta,\qquad \E_X\left[U^4\right]\ll h\delta+(h\delta)^2,\qquad
 \E_X\left[(V_{\cS}+V_{\cD})U^2\right]\ll T^{O(1)} L^{.005}.
\end{equation}
For $U$ the argument is exactly the independent centered calculation of Section~\ref{sec:variance}, now with primes at most $y$ and $X\ge y^{100}$. Also $\E_X\left[V_{\cS}^2\right]\ll h\delta+(h\delta)^2$ by the same calculation without centering, so Cauchy's inequality handles $V_{\cS}$.

For $V_{\cD}$ fix $z=n+i$ in this sum. Split $U$ into the summand at $z$ and the other terms, using $(a+b)^2\le2a^2+2b^2$. The first part costs $O(\delta'(\delta+\delta^2))$ per $i$ by counting multiples of one prime of $\cD$ and at most two of $\cS$. In the other part expand the square and apply Lemma~\ref{lem:count} with $d=1$, $t_j=j-i$ and the two character factors in $\Psi$. After replacement by the periodic means the square, for each fixed $z\bmod q$, is at most $h\delta+\delta^2$. Indeed the variance is at most $h\delta$ and the deletion of the one term leaves mean $-\chi(z)\delta$. Thus this part costs $O(\delta'(h\delta+\delta^2)+h^2 Z^{-1/4})$ per $i$. Shifting the endpoints by $i$ here and below has negligible cost, since each divisor count for positive integers up to $2X$ is $O(\log X)$ and $X\ge y^{100}$. This proves~\eqref{eq:moments}.

The clipping error for $G_h$ is at most $\left(\E_X\left[|G_h|^2\right]\,\E_X\left[U^4\right]\right)^{1/2}/J$, and for the two marked sums together it is bounded by the last moment in~\eqref{eq:moments} divided by $J$. Both are $o(1)$ by the choice of $\beta$. The error in~\eqref{eq:linear} times $J$ is also $o(1)$, since $h(\delta')^2\ll T^{O(1)}L^{-.015}$. We obtain
\begin{equation}\label{eq:comparison}
 \left|\E_X\left[(G_h-2G_{\cS}-2G_{\cD})U\right]\right|\ll T^2\sqrt{h\delta}+o(1).
\end{equation}

We now evaluate the three correlations. In the first two one may replace $g(z)$ by the convolution cut at $D_*$ and take periodic means. The errors are $o(1)$ by~\eqref{eq:tail} and $X\ge y^{100}$, since there are at most two primes up to $y$ and the periods divide $qd$ times their product. Conditional on the residue modulo $qd$, the contribution of each $p\in\cS$ to $U$ has mean zero. Hence $\E_X\left[G_h U\right]=o(1)$. For the second correlation distinct primes cancel for the same reason. For equal primes the shifts must agree, since $p>h$. Consequently
\[
 \E_X\left[G_{\cS} U\right]=h\delta\,\E_0\left[g(n)\chi(n)\right]+o(1).
\]

Finally the terms of $G_{\cD}U$ with equal shifts cost $O(h\delta\delta')$ by counting multiples. For the other terms expand $g(z)$ with $z=n+i=d\ell m$, $\ell\in\cD$, $d\le D_*$. Apply Lemma~\ref{lem:count} with the single shift $j-i$ and $\Psi(\ell,m)=\chi(\ell m)\chi(d\ell m+j-i)$. The sum of the errors is $\ll h^2 Z^{-1/4}T^{O(1)}$. After replacement the prime count contributes $\delta$ and the sum over $j\ne i$ of the second character is $-\chi(d\ell m)$. This leaves $O(T^{O(1)}h\delta\delta')=o(1)$. In these computations the cutoff error even with the two divisor counts is negligible by~\eqref{eq:tail} and $\log X\le L$.

By~\eqref{eq:principal} and~\eqref{eq:products} the left hand side of~\eqref{eq:comparison} is at least $cT^{-C_1}h\delta-o(1)$ for an absolute $C_1$ independent of $C_0$. Taking $C_0>2C_1+10$ gives a contradiction.
\end{proof}

\section{When the exceptional set is small}\label{sec:small}

We next prove the converse estimate needed for the iteration. If the exceptional primes above $Z$ are too sparse, we can see many Fourier coefficients of the summatory function at once. The use of a product of nonnegative trigonometric polynomials will give their sum in place of the square root of the sum of their squares.

\begin{lemma}\label{lem:small}
There is an absolute $c_0>0$ such that if $\delta(Y_0)\le\exp(-\lambda T^2)$ then $D_F(N)\ge c_0 T^2$.
\end{lemma}

\begin{proof}
Put $u=\lambda T^2$ and $X=\lfloor Y_0\rfloor$. By counting exceptional multiples and squares above $Z$ we have $\E_X\left[|f-g|\right]\ll e^{-u}$. Lemma~\ref{lem:bessel} with $M=e^{u/2}$ shows that at most $T^{O(1)}$ exceptional primes lie below $M$. In particular the exceptional primes between $\exp((\log T)^2)$ and $M$ have reciprocal sum $o(1)$. Those between $M$ and $Z$ have bounded reciprocal sum by Mertens' theorem, since $\log Z/\log M=2/\lambda$.

For $d$ supported on primes at most $Z$ define
\[
 B(d)=\sqrt q\left|\sum_{k\ge1}\frac{a_Z(dk)\chi(k)}k\right|.
\]
The proof of~\eqref{eq:gauss} gives, for $(b,qd)=1$,
\begin{equation}\label{eq:partial}
 \left|\E_X\left[S_f(n)e(-bn/(qd))\right]\right|
 =\frac{B(d)}{qd\,|1-e(-b/(qd))|}+O(qd e^{-u})
\end{equation}
when $qd\le e^{u/3}$. The numerator in the main term is independent of $b$.

For an odd exceptional prime $\ell\le Z$, including $\ell$ to the first power in a squarefree $d$ multiplies $B(d)$ by
\[
 \ell\frac{1-H_\ell(1)}{H_\ell(1)}\ge \frac43 .
\]
Indeed $H_\ell(1)\le1-2/\ell+2/\ell^2$ by the first two terms of the local series for $f\chi$. Let $\cA$ be the exceptional primes up to $\exp((\log T)^2)$. If it has at least $C\log T$ members, take $m$ to be the product of $\lceil C\log T\rceil$ of them. For large absolute $C$,~\eqref{eq:products} gives $B(m)\gg T^3$, whereas $\log(qm)=O((\log T)^3)$. Taking $b=1$ in~\eqref{eq:partial} contradicts $|S_f|\le T^2$.

We may therefore assume $|\cA|\le C\log T$. If the current set has $s$ members and its largest prime exceeds $\exp(2(5/4)^s)$, delete that prime and repeat. The deleted primes have bounded reciprocal sum because the successive values of $s$ are distinct. Let $m$ be the product of the remaining $s$ primes, allowing $m=1$. We have
\begin{equation}\label{eq:balanced}
 \log(qm)\ll(\log T)^3,\qquad B(m)\gg\sqrt q\,(4/3)^s\gg\log(2qm).
\end{equation}
For the middle inequality, the local factors outside $m$ have product bounded below by an absolute constant, by the reciprocal sum bounds and~\eqref{eq:twolocal}. At each prime of $m$ the new factor has absolute value at least $2-2/\ell\ge4/3$. The last inequality follows from $\log m\le 2s(5/4)^s$.

Choose any prime $p\mid q$. Let $P$ be the least positive power of $p$ exceeding $1000qm$, so $\log P\ll\log(2qm)$. Set
\[
 k=\left\lfloor\frac{u}{5\log P}\right\rfloor,\qquad \alpha_i=\frac1{qmP^i}\quad(1\le i\le k).
\]
Since $p\mid q$, all $B(mP^i)$ equal $B(m)$. Consider the nonnegative product
\[
 R(n)=\prod_{i=1}^k\left(1+\Re(\xi_i e(-\alpha_i n))\right),\qquad |\xi_i|=1,
\]
choosing the phases so that the linear terms in $\E_X\left[S_f R\right]$ contribute positively. Each contributes at least $B(m)/(2\pi)-O(e^{-u/2})$ by~\eqref{eq:partial}. No nonempty signed sum of the $\alpha_i$ is zero modulo one. Its denominator divides $qmP^k$, so $\E_X\left[R\right]=1+O(2^k qmP^k/X)=1+o(1)$.

For a term using at least two indices, let $i,j$ be the least and greatest. Its frequency has absolute value between $\alpha_i/2$ and $2\alpha_i$. Its numerator over $qmP^j$ is prime to $p$, so no power of $p$ cancels. If its reduced denominator is not a multiple of $q$, the periodic coefficient of $g$ is zero by the argument for~\eqref{eq:gauss}. Otherwise the denominator is $qm'P^j$ with $m'\mid m$, and $B(m'P^j)\le B(m)$. In either case the absolute correlation with $S_f$ is at most
\[
 m B(m) P^{i-j}+O(e^{-u/2}).
\]
For each pair $i<j$ the sum of the absolute multipliers in the expansion is $2^{j-i-1}$. The total contribution of these terms is therefore at most $kB(m)/100+o(1)$. The constant term costs at most $D$. Since $\left|\E_X\left[S_f R\right]\right|\le D\,\E_X\left[R\right]$, we obtain
\[
 D\gg k B(m)\gg \frac{uB(m)}{\log(2qm)}\gg T^2
\]
by~\eqref{eq:balanced}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mult}]
Take $T=t=\log\log N$. If $D_F(N)<\min(1,c_0)T^2$, Lemma~\ref{lem:small} gives $\delta(Y_0)>\exp(-\lambda t^2)$. Starting at $Y_0$ we may apply Lemma~\ref{lem:growth} at least $\lfloor t/(4\log 200)\rfloor$ times. Hence
\[
 \delta(Y_1)>\exp\left(-\lambda t^2+\frac t{200}\left\lfloor\frac{t}{4\log 200}\right\rfloor\right)>1
\]
for large $N$, contradicting Lemma~\ref{lem:initial}.
\end{proof}

\section{A fixed multiplicative function}\label{sec:fixed}

We return to the absolute choice of $\beta$ in Sections~\ref{sec:character}--\ref{sec:small}. The character $\chi$ and the cutoff $Z$ can change with $N$. To compare different lengths, we measure disagreement with the best character on an interval of primes that can be used at either length.

For real $u$ sufficiently large put
\[
 N(u)=\lfloor\exp(e^u)\rfloor,\qquad y(u)=\exp(e^{.27u}),\qquad r=3/2,\qquad
 I(u)=(y(u),y(u)^{200}].
\]
Let
\[
 E_F(u)=\min_\psi\sum_{\substack{p\in I(u)\\F(p)\ne\psi(p)}}\frac1p,
\]
where $\psi$ runs over primitive real characters of conductor at most $\log y(u)$, including the character of conductor one. At most one candidate gives a sum below one. Indeed, the product of two distinct candidates is nonprincipal modulo the least common multiple of their conductors. By Siegel--Walfisz and partial summation the reciprocal sum of the primes where they disagree is $\tfrac12\log 200+o(1)>2$.

\begin{lemma}\label{lem:adjacent}
Put $c_*=\min(1,c_0)/2$. If $D_F(N(u))<c_*(\log N(u))^{2\beta}$, then
\[
 E_F(u)\ge\exp(-10^{-6} e^{2\beta u}),\qquad
 E_F(ru)\ge\exp(10^{-4}u^2)E_F(u),\qquad E_F(ru)\le1.
\]
\end{lemma}

\begin{proof}
Take $N=N(u)$ and $T=L^\beta$. The character in Lemma~\ref{lem:character} is eligible at both $u$ and $ru$. Both intervals lie between $Y_0$ and $Y_1$ since $1/4<.27<.405<1/2$. Since the normalization at two does not change these prime values, Lemma~\ref{lem:initial} and uniqueness give
\[
 E_F(v)=\delta(y(v)^{200})-\delta(y(v))\le L^{-1/50}\qquad(v=u,ru)
\]
with the same $\delta$ on the right. By Lemma~\ref{lem:small}, $\delta(Y_0)>e^{-\lambda T^2}$. Lemma~\ref{lem:growth} at $y(u)$ gives the first inequality since $L\le e^u$.

Put $k=\lfloor .135u/\log 200\rfloor$. Then $y(u)^{200^k}\le y(ru)$. Starting at $y(u)^{200}$, apply Lemma~\ref{lem:growth} $k-1$ times and use monotonicity. One more application at $y(ru)$ gives
\[
 E_F(ru)\ge (L^{1/200}-1)L^{(k-1)/200} E_F(u).
\]
The logarithm of the factor is $(.135/(200\log 200)+o(1))u^2>10^{-4}u^2$.
\end{proof}

The next observation bounds the number of lengths we need to try. In particular the length can be chosen simultaneously for functions whose prime values agree on two specified intervals.

\begin{lemma}\label{lem:list}
For large $U$ put $u_j=r^j U$ and $J=\min\{j:u_j\ge e^{\beta U}\}$. Given any $b_0,\ldots,b_{J+1}\ge0$, some $0\le j\le J$ satisfies
\[
 D_F(N(u_j))\ge c_*(\log N(u_j))^{2\beta}
\]
for every multiplicative sign function $F$ for which
\[
 b_i e^{-10^{-5}u_i^2}\le E_F(u_i)\le b_i e^{10^{-5}u_i^2}\qquad(i=j,j+1).
\]
\end{lemma}

\begin{proof}
Otherwise choose a counterexample at each index, possibly a different function each time. By Lemma~\ref{lem:adjacent} all the $b_i$ are positive. Passing from the two observed values to the prescribed ones gives
\[
 \log(b_{j+1}/b_j)\ge (10^{-4}-10^{-5}(1+r^2))u_j^2=6.75\cdot10^{-5}u_j^2.
\]
Yet $\log b_0\ge-10^{-6}e^{2\beta U}-10^{-5}U^2$ and $\log b_{J+1}\le10^{-5}r^2u_J^2$. Even the last increment alone rules this out since $u_J\ge e^{\beta U}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Fix $F$ and take $b_i=E_F(u_i)$ in Lemma~\ref{lem:list}. For every sufficiently large $U$ the lemma gives an index $j$ for which $N=N(u_j)$ satisfies
\[
 D_F(N)\ge c_*(\log N)^{2\beta}\ge(\log N)^\beta.
\]
The second inequality holds for all sufficiently large $U$ since $N\ge N(U)\to\infty$. We therefore obtain infinitely many such $N$, with $\kappa=\beta$.

If $F$ is completely multiplicative, choose $m\le N$ at which the maximum of the absolute partial sums is attained. Then
\[
 \left|\sum_{n\le m}F(n)\right|=D_F(N)\ge(\log N)^\kappa\ge(\log m)^\kappa.
\]
The indices $m$ are unbounded because $(\log N)^\kappa$ tends to infinity. This proves the second assertion.
\end{proof}

\end{document}